\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hmargin=28mm,top=27mm,bottom=27mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{needspace,xcolor}
\definecolor{linkblue}{RGB}{26,62,117}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
 bookmarksopen=true,bookmarksopenlevel=1,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Formal codegrees, differents and maximal orders of fusion categories},
 pdfauthor={Sebastian Burciu, Jingcheng Dong, S\'ebastien Palcoux},
 pdfsubject={Joint working draft for discussion},
 pdfkeywords={fusion categories, formal codegrees, different, maximal orders, global dimension}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[theorem]{Remark}
\newtheorem*{afterremark}{Remark}
\numberwithin{equation}{section}
\newcounter{trivalentdisplay}[section]
\newcommand{\trivalenttag}{\stepcounter{trivalentdisplay}\tag{\thesection.\Alph{trivalentdisplay}}}
\allowdisplaybreaks[1]
\title[Formal codegrees, differents and maximal orders]{Formal codegrees, differents and maximal orders\\ of fusion categories}
\author[S. Burciu]{Sebastian Burciu}
\author[J. Dong]{Jingcheng Dong}
\author[S. Palcoux]{S\'ebastien Palcoux}
\dedicatory{GPT-6.3 Astra assisted with the research and preparation of this manuscript.\\
Complete human verification is pending.}
\date{3 January 2027. Joint working draft for discussion}
\begin{document}
\raggedbottom
\begin{abstract}
For any irreducible character of a fusion ring, the different of its
character field divides the principal ideal generated by its formal
codegree. For a complex fusion category this implies that every prime
dividing the norm of a formal codegree occurs with exponent at least
half the degree of the codegree. If no integer greater than one divides
the codegree, the Frobenius--Perron character identifies the Grothendieck
ring with the full ring of integers of the field generated by the codegree.

We also classify complex fusion categories whose global dimension
$D$ has degree $d$ and norm $p^a$, where $p$ is prime and $0<a\le d$.
If $D\ne p$, then $p=2d+1$. Up to Galois conjugacy and tensor
equivalence, the only possibilities are the adjoint subcategory of
$\mathcal C(\mathfrak{sl}_2,p-2)$ for $a=d-1$ and the category of local
modules over $\mathbf1\oplus V_{2p-2}$ in
$\mathcal C(\mathfrak{sl}_2,2p-2)$ for $a=d$.
This proves Conjectures~6.3 and~6.4 of Meng, Schopieray and Yu
without assuming pivotality.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:introduction}

Meng, Schopieray and Yu \cite{MSY} proved that a complex fusion
category of prime global dimension is pointed, with a single exception
at $5$, the product of the Fibonacci category with its nontrivial
Galois conjugate. They asked what happens when the \emph{norm} of the
global dimension is a prime power. A related question asks how small
the exponent of any given prime in the norm of a formal codegree can be.
We answer both questions in the ranges of their Conjectures~6.3 and~6.4.

Throughout, $\mathcal C$ is a fusion category over $\mathbb C$.
Its global dimension $D=\dim(\mathcal C)$ is the sum of the squared
norms of its simple objects \cite[Def.~2.2]{ENO}. Its Frobenius--Perron
dimension is $\Delta=\operatorname{FPdim}(\mathcal C)
=\sum_X\operatorname{FPdim}(X)^2$, where $X$ runs over the simple
isomorphism classes. For an algebraic number $x$, we compute $N(x)$
and $\operatorname{Tr}(x)$ in $\mathbb Q(x)$ unless indicated otherwise.

Suppose that $D$ has degree $d$ and $N(D)=p^a$ with $p$ prime and
$0<a\le d$. For $D\ne p$ we obtain $p=2d+1$ in both cases. In the
strict case $a<d$ the Grothendieck ring is a maximal order in one
number field. At the boundary $a=d$ it has index $p$ in the product
of two rings of integers. The two orders lead to different simple
bases and different tensor categories.

For an odd prime $p\geq5$, let $T_p$ denote the adjoint subcategory of
the standard level $p-2$ fusion category of type $\mathfrak{sl}_2$.
Its simple objects are the even labels $0,2,\ldots,p-3$. The adjoint
subcategory of a fusion category is the fusion subcategory generated
by all simple constituents of $X\otimes X^*$ for simple $X$.

\Needspace{7\baselineskip}
\begin{theorem}\label{thm:main}
Let $\mathcal{C}$ be a fusion category over $\mathbb C$. Suppose that
$d=[\mathbb Q(\dim(\mathcal{C})):\mathbb Q]$ and
$N(\dim(\mathcal{C}))=p^a$ for a prime $p$ and an integer $0<a<d$.
Then
\begin{equation}\label{eq:result}
 p=2d+1,\qquad a=d-1,\qquad |\operatorname{Irr}(\mathcal{C})|=d.
\end{equation}
Moreover, $\mathcal{C}$ is tensor equivalent to a Galois conjugate of $T_p$.
\end{theorem}

When $a=d$ and $D\ne p$, the rank is $d+2$ and the category is
tensor equivalent to a Galois conjugate of $B_p$, the category of local
modules over $\mathbf1\oplus V_{2p-2}$ in
$\mathcal C(\mathfrak{sl}_2,2p-2)$. Sections~\ref{sec:boundary}--\ref{sec:proper}
prove the numerical assertions (Theorem~\ref{thm:boundary}).
Sections~\ref{sec:boundary-basis} and~\ref{sec:tensor} recover the
simple basis and the tensor structure (Theorem~\ref{thm:boundary-tensor}).
Together these results give \cite[Conj.~6.4]{MSY}.

The distinction between $D$ and $\Delta$ is important. We use that
$\Delta$ is a formal codegree and make no such assumption about $D$.

Recall that $K_0(\mathcal{C})$ is the free abelian group on simple classes
with multiplication induced by the tensor product. For an irreducible
representation $E$ of its complexification with character $\chi_E$, the
formal codegree is
\begin{equation}\label{eq:codegree}
 f_E=\frac{1}{\dim_{\mathbb C} E}\sum_{X\in\operatorname{Irr}(\mathcal{C})}
                 \chi_E([X])\chi_E([X^*]).
\end{equation}
In particular the Frobenius--Perron character has codegree $\Delta$.
An algebraic integer $f$ will be called indivisible if $f/m$ is not an
algebraic integer for any integer $m>1$.

\begin{theorem}\label{thm:fp}
Let $\mathcal{C}$ be a fusion category over $\mathbb C$ for which
$\Delta=\operatorname{FPdim}(\mathcal{C})$ is indivisible and $N(\Delta)=p^b$
with $p$ prime and $b>0$. Put $r=|\operatorname{Irr}(\mathcal{C})|$.
Then $p=2r+1$, $b=r-1$, and
\begin{equation}\label{eq:fpvalue}
 \operatorname{FPdim}(\mathcal{C})=\frac{p}{4\sin^2(\pi/p)}.
\end{equation}
The category $\mathcal{C}$ is tensor equivalent to a Galois conjugate of $T_p$.
\end{theorem}

Our starting point is the divisibility of a formal codegree by the
different of its character field (Theorem~\ref{thm:different}).
It gives both the prime-by-prime norm bound of \cite[Conj.~6.3]{MSY}
and the maximal order criterion (Corollaries~\ref{cor:half}
and~\ref{cor:maximal}). These results appeared in
\cite[\S4.2]{BDP} with proofs in \cite{App}. We give an integrated proof
in Section~\ref{sec:differents}, using the trace of the reciprocal
codegree to recover the entire character orbit.

We first reduce Theorem~\ref{thm:main} to Theorem~\ref{thm:fp}.
The main step in the latter is to exclude proper subfields of
$\mathbb Q(\zeta_p)^+$, where $\zeta_p=\exp(2\pi i/p)$ and the superscript
$+$ denotes the maximal real subfield. We adapt the dimension-block method
of \cite[Lem.~4.1, Thm.~5.1 and Note~5.6]{Sch26} to a formal codegree
by using the sign object in \cite[\S2, (1)--(3)]{MSY}. The arithmetic
step uses Gaussian periods as in \cite[Lem.~3.1]{MSY}.

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Theorem~\ref{thm:fp}]
By \cite[Prop.~8.22]{ENO}, $D/\Delta$ is an algebraic integer.
If $\Delta/m$ were integral for an integer $m>1$, so would be $D/m$.
This would imply $m^d\mid p^a$, contrary to $a<d$.
Taking norms in the compositum $L=\mathbb Q(D,\Delta)$ gives
\begin{equation}\label{eq:compositum}
 N(\Delta)^{[L:\mathbb Q(\Delta)]}
 \ \bigm|\ p^{a[L:\mathbb Q(D)]}.
\end{equation}
Every conjugate of $\Delta$ is strictly greater than one. Indeed,
$\mathcal{C}$ is nontrivial, and the conjugates of the dimensions
$\operatorname{FPdim}(X)$ are real and nonzero. To see reality, observe
that $2\operatorname{FPdim}(X)$ is an eigenvalue of the symmetric
integral matrix of multiplication by $[X]+[X^*]$. Now use the sum of
squares defining $\Delta$, including the unit contribution.
Thus \eqref{eq:compositum} gives $N(\Delta)=p^b$ for some $b>0$.

By Proposition~\ref{prop:order},
$r=[\mathbb Q(\Delta):\mathbb Q]=b+1$, where $r$ is the rank.
We claim that $d\leq r$. In the sphericalization $\mathcal{D}$ of
$\mathcal{C}$, each simple $X$ has two lifts $X^\pm$ with spherical
dimensions $\pm q_X$, where $\sum_X q_X^2=D$
\cite[Def.~7.21.9 through Rem.~7.21.11 and proof of Thm.~7.21.12]{EGNO},
\cite[\S2 and \S3, (4)]{MSY}. Extend the $d$ embeddings of
$\mathbb Q(D)$ to the field of the $q_X$. The resulting conjugates of
the dimension character of $K_0(\mathcal{D})$ are distinct, since
their values on the chosen lifts $X^+$ recover the conjugates of $D$
by the sum of squares. Distinct algebra characters are linearly
independent. Indeed, for any one of them we can multiply elements
which it sends to $1$ and which the other characters, one at a time,
send to $0$. All these characters vanish on $[X^+]+[X^-]$ for every
$X$. Their span therefore has dimension at most $r$.

On dividing the exponents in \eqref{eq:compositum} by
$[L:\mathbb Q]$, we obtain
\begin{equation}\label{eq:degree}
 \frac{r-1}{r}=\frac br\leq\frac ad\leq\frac{d-1}{d}.
\end{equation}
It follows that $r\leq d$. Thus $d=r$ and $a=b=d-1$.
Now the numerical part of Theorem~\ref{thm:fp} gives $p=2d+1$.
The tensor equivalence follows from the last assertion of that theorem.
\end{proof}

\section{The different and the integral order}\label{sec:differents}

\subsection{The trace construction}
For a number field $K$
write $\mathcal O_K$ for its ring of integers and $\mathfrak D_K$ for
its different over $\mathbb Q$. The codifferent is the trace dual
\[
 \mathfrak D_K^{-1}
 =\{u\in K:\operatorname{Tr}_{K/\mathbb Q}(u\mathcal O_K)
                  \subseteq\mathbb Z\}.
\]

\begin{theorem}\label{thm:different}
Let $R$ be a fusion ring with distinguished basis $B$. Let $E$ be an
irreducible representation of $\mathbb C\otimes R$ with character
$\chi_E$, character field $K=\mathbb Q(\chi_E(b):b\in B)$ and formal
codegree $f=f_E$. Then $\mathfrak D_K$ divides $f\mathcal O_K$.
\end{theorem}

\begin{proof}
Left multiplication by $b^*$ is adjoint to left multiplication by $b$
in the orthonormal basis $B$. Thus the regular representation is
semisimple and each irreducible representation occurs in it. In
particular $\chi_E(b)$ is a sum of eigenvalues of an integral matrix
and belongs to $\mathcal O_K$.

Let $\varepsilon_E$ be the primitive central idempotent of $E$. By
\cite[Lem.~2.3]{Ost},
\begin{equation}\label{eq:central-codegree}
 f\varepsilon_E=\sum_{b\in B}\chi_E(b^*)b,\qquad
 f\dim E=\sum_{b\in B}|\chi_E(b)|^2.
\end{equation}
The second identity follows by taking the trace on $E$ and using
$\chi_E(b^*)=\overline{\chi_E(b)}$. In particular $f\in K$ and $f>0$.
For $u\in\mathfrak D_K^{-1}$ form the element
\begin{equation}\label{eq:codifferent-lift}
 z_u=\sum_{b\in B}\operatorname{Tr}_{K/\mathbb Q}
                  (u\chi_E(b^*))b
     =\sum_{\sigma:K\hookrightarrow\mathbb C}
                   \sigma(uf)\varepsilon_{\sigma E}\ \in R .
\end{equation}
Indeed, extend each embedding to an automorphism of $\mathbb C$ and
apply it to \eqref{eq:central-codegree}. The conjugate characters are
distinct since the values of $\chi_E$ generate $K$. Hence $z_u$ acts on $E$
by $uf$. As an eigenvalue of an integral matrix, $uf$ belongs to
$\mathcal O_K$. This gives $f\mathfrak D_K^{-1}\subseteq\mathcal O_K$,
as asserted.
\end{proof}

For a prime $\mathfrak p$ of a number field above a rational prime
$\ell$, write $v_{\mathfrak p}$ for the ideal exponent and
$e=v_{\mathfrak p}(\ell)$. We use the local estimate
\begin{equation}\label{eq:local-different}
 v_{\mathfrak p}(\mathfrak D_K)\ge e-1,\qquad
 v_{\mathfrak p}(\mathfrak D_K)=e-1\ \Longleftrightarrow\ \ell\nmid e .
\end{equation}
Indeed, after completing and passing to the maximal unramified
subextension, the remaining extension is totally ramified of degree $e$.
A uniformizer $\pi$ generates its integer ring over the unramified
base. If $P$ is its Eisenstein polynomial, the different is generated
by $P'(\pi)$ \cite[Ch.~III]{Serre}. Every term except $e\pi^{e-1}$
has valuation at least $e$, giving \eqref{eq:local-different}.

\subsection{Norms and maximal orders}
\begin{corollary}[Meng--Schopieray--Yu, Conjecture 6.3]\label{cor:half}
Suppose $R=K_0(\mathcal C)$ for a complex fusion category $\mathcal C$.
For $E,K,f$ as in Theorem~\ref{thm:different}, set $F=\mathbb Q(f)$ and $s=[F:\mathbb Q]$. For each prime $\ell$
dividing $N(f)$ we have $v_\ell(N(f))\ge s/2$, and for $\ell=2$
the bound improves to $s$. More precisely, if $0<v_\ell(f)<1$ with
$v_\ell(\ell)=1$, the induced prime of $K$ is tamely ramified of
index $e>1$ and $v_\ell(f)=1-1/e$.
\end{corollary}

\begin{proof}
By Ostrik's $d$-number theorem \cite[Thm.~1.2]{Ost} the ratios of
conjugates of $f$ are algebraic units. Thus for any extension of
$v_\ell$ to $\overline{\mathbb Q}$,
\[
 v_\ell(N(f))=s\,v_\ell(f).
\]
If $0<v_\ell(f)<1$, then $e>1$ and Theorem~\ref{thm:different} gives
\[
 e-1\le v_{\mathfrak p}(\mathfrak D_K)\le v_{\mathfrak p}(f)
       =e\,v_\ell(f)\le e-1 .
\]
Thus \eqref{eq:local-different} gives tame ramification and
$v_\ell(f)=1-1/e\ge 1/2$. For $v_\ell(f)\ge1$ the norm bound is immediate.
By \cite[Thm.~8.51]{ENO}, $K$ is contained in a cyclotomic field.
At $2$ the inertia group of such a field fixes all roots of unity
of odd order and is a $2$-group. Thus $e>1$ at $2$ is incompatible
with tame ramification.
\end{proof}

The lower bound is attained for the Fibonacci fusion rule $X^2=1+X$,
whose positive character has codegree $(5+\sqrt5)/2$ of norm $5$.

\begin{corollary}\label{cor:maximal}
With the notation of Corollary~\ref{cor:half}, suppose $f$ is
indivisible. All formal codegrees are Galois conjugate to $f$,
the rank is $s$, and the Frobenius--Perron character gives
\[
 K_0(\mathcal C)\simeq\mathcal O_F,\qquad
 (\Delta)=(f)=\mathfrak D_F .
\]
If $N(f)=p^b$ with $p$ prime and $b>0$, then $p$ is odd,
$F\subseteq\mathbb Q(\zeta_p)^+$, $p$ is totally ramified in $F$,
$b=s-1$ and $s\mid(p-1)/2$.
\end{corollary}

\begin{proof}
We first recover the orbit and rank assertions of
\cite[Thm.~4.4]{Sch}. Since $f$ is a $d$-number, $v_\ell(f)$ is
independent of the choice of the prime above $\ell$. Indivisibility
therefore gives $v_\ell(f)<1$ for every $\ell$. At every prime
$\mathfrak q$ of $F$ over $\ell$ we have
\[
 v_{\mathfrak q}(f)\le v_{\mathfrak q}(\ell)-1
             \le v_{\mathfrak q}(\mathfrak D_F).
\]
Consequently $1/f\in\mathfrak D_F^{-1}$, so
$\operatorname{Tr}_{F/\mathbb Q}(1/f)$ is an integer. It is positive
by \eqref{eq:central-codegree} applied to the conjugate representations.
Taking the unit coefficient in $\sum_U\varepsilon_U=1$, where $U$
runs through the irreducible representations of $\mathbb C\otimes R$,
gives
\[
 1=\sum_U\frac{\dim U}{f_U}
 \ \ge\ (\dim E)[K:F]\operatorname{Tr}_{F/\mathbb Q}(1/f)\ \ge\ 1 .
\]
The middle expression is exactly the contribution of the orbit of $E$.
Hence there is just one orbit, $\dim E=1$ and $K=F$.
The complexified algebra is a product of $s$ copies of $\mathbb C$.

The field $F$ is Galois by cyclotomicity. Thus the Frobenius--Perron
character $\chi$, being a conjugate of $\chi_E$, also has field $F$,
and $\Delta$ is conjugate to $f$. The image of $\mathbb Q\otimes R$
under $\chi$ is a finite-dimensional domain and hence a field,
necessarily $F$. Equality of dimensions gives injectivity.
Since $(\Delta)=(f)$ by the $d$-number property, the preceding local
inequalities and Theorem~\ref{thm:different} give
$(\Delta)=(f)=\mathfrak D_F$, with tame ramification everywhere.
Now \eqref{eq:codifferent-lift} applied to $\chi$ yields
$\chi(z_u)=u\Delta$ for each $u\in\mathfrak D_F^{-1}$. These values
exhaust $\mathcal O_F$, proving the claimed integral isomorphism.

Finally suppose $N(f)=p^b$. Precisely $p$ ramifies in $F$.
In a cyclotomic field containing $F$, the inertia subgroup at each
prime $\ell$ is the factor acting on roots of $\ell$-power order.
Taking invariants under the factors with $\ell\ne p$ gives
$F\subseteq\mathbb Q(\zeta_{p^t})$ for some $t\ge1$. Thus $p$ is
totally ramified, and $p\nmid s$ by tameness. The kernel of reduction
from $(\mathbb Z/p^t\mathbb Z)^\times$ to $\mathbb F_p^\times$
is a $p$-group, so it fixes $F$. As $F$ is real and $s>1$, this
forces $p$ odd and $F\subseteq\mathbb Q(\zeta_p)^+$.
The unique prime over $p$ has norm $p$ and different exponent $s-1$,
so $b=s-1$.
\end{proof}

\subsection{The trace form in the prime-power case}\label{sec:arithmetic}

\begin{proposition}\label{prop:order}
Let $\mathcal{C}$ be a fusion category over $\mathbb C$ whose
Frobenius--Perron dimension $\Delta$ is indivisible and satisfies
$N(\Delta)=p^b$ with $p$ prime and $b>0$.
Put $F=\mathbb Q(\Delta)$ and $r=|\operatorname{Irr}(\mathcal{C})|$.
Then $p$ is odd, $r=[F:\mathbb Q]=b+1$, and
$F\subseteq\mathbb Q(\zeta_p)^+$.
The Frobenius--Perron character identifies $K_0(\mathcal{C})$ with the
ring of integers $\mathcal{O}_F$. The element $\alpha=p/\Delta$ satisfies
\begin{equation}\label{eq:alpha}
 \alpha\in\mathcal{O}_F,\qquad
 N_{F/\mathbb Q}(\alpha)=p,\qquad
 \operatorname{Tr}_{F/\mathbb Q}(\alpha)=p.
\end{equation}
The Frobenius--Perron dimensions of the simples form an orthonormal
integral basis for the form
\begin{equation}\label{eq:pairing}
 (x,y)\longmapsto\operatorname{Tr}_{F/\mathbb Q}(xy/\Delta)
 \qquad (x,y\in F).
\end{equation}
\end{proposition}

\begin{proof}
Apply Corollary~\ref{cor:maximal} to $\Delta$. If $\mathfrak p$ is the unique
prime above $p$, then $(p)=\mathfrak p^r$ and
$(\Delta)=\mathfrak p^{r-1}$. This proves integrality and the norm
assertion of \eqref{eq:alpha}.

For each simple $X$ let $d_X=\operatorname{FPdim}(X)$.
Injectivity and $d_X=d_{X^*}$ imply $X\simeq X^*$. For each embedding
$\sigma:F\hookrightarrow\mathbb R$ the vector
$(\sigma(d_X))_X$ is a common eigenvector for the symmetric fusion
matrices. Two distinct embeddings give different eigenvalues for some
matrix, since the $d_X$ generate $F$. Thus the square matrix
$A=(\sigma(d_X))_{\sigma,X}$ satisfies
\begin{equation}\label{eq:matrix-orth}
 AA^{\mathrm t}=\operatorname{diag}(\sigma(\Delta)),\qquad
 A^{\mathrm t}\operatorname{diag}(\sigma(\Delta)^{-1})A=I_r .
\end{equation}
The second identity in \eqref{eq:matrix-orth} is the orthonormality
assertion for \eqref{eq:pairing}. Its unit entry gives
$\operatorname{Tr}_{F/\mathbb Q}(1/\Delta)=1$, as required.
\end{proof}

\begin{rem}\label{rem:example}
The arithmetic statements in Proposition~\ref{prop:order} alone allow
a proper subfield. In the based ring with $X^2=1+3X$ the positive
dimension of $X$ is $(3+\sqrt{13})/2$. Its Frobenius--Perron codegree is
$(13+3\sqrt{13})/2$ of norm $13$. The ring is the full ring of integers
of $\mathbb Q(\sqrt{13})$ and the codegree generates its different.
Here $r=2$ and $13>2r+1$. The two reciprocal codegrees differ
in absolute value by $3/\sqrt{13}$, violating the bound in
Proposition~\ref{prop:Fourier} by a factor of three.
\end{rem}

\section{A Fourier estimate for formal codegrees}\label{sec:fourier}

We use the Hermitian inner product linear in its second variable.
In the Fourier arguments, characters of finite abelian groups are
homomorphisms to $\mathbb C^\times$. We give a direct proof of the
following consequence of \cite[Lem.~4.1]{Sch26}.

\begin{lemma}\label{lem:local}
Let $R=\mathbb Z/p^\nu\mathbb Z$ for a prime $p$ and $\nu\geq1$.
In $\operatorname{SL}_2(R)$ put
\begin{equation}\label{eq:generators}
 n(t)=\begin{pmatrix}1&t\\0&1\end{pmatrix},\qquad
 h(a)=\begin{pmatrix}a&0\\0&a^{-1}\end{pmatrix},\qquad
 w=\begin{pmatrix}0&-1\\1&0\end{pmatrix}
\end{equation}
for $t\in R$, $a\in R^\times$. Let $\pi$ be a unitary representation
and $P$ the orthogonal projection onto the subspace fixed by
$U=\{n(t):t\in R\}$. If $Px=x$ and $\pi(h(a))x=\xi(a)x$
for a nontrivial character $\xi$ of $R^\times$, then
\begin{equation}\label{eq:local}
 \|P\pi(w)x\|^2\leq p^{-1}\|x\|^2 .
\end{equation}
\end{lemma}

\begin{proof}
Let $n^-(t)$ be the transpose of $n(t)$. Conjugating the averaging
operator $P$ by $\pi(w)$ and replacing $t$ by $-t$ gives
\begin{equation}\label{eq:average}
 \|P\pi(w)x\|^2=\frac{1}{|R|}\sum_{t\in R}
              \langle x,\pi(n^-(t))x\rangle .
\end{equation}
For $t\in R^\times$ we have
$n^-(t)=n(t^{-1})h(t^{-1})w n(t^{-1})$.
Thus the corresponding summand in \eqref{eq:average} is
$\xi(t^{-1})\langle x,\pi(w)x\rangle$. These terms sum to zero.
There are $|R|/p$ remaining terms, each bounded in modulus by
$\|x\|^2$. This gives \eqref{eq:local}.
\end{proof}

\begin{proposition}\label{prop:Fourier}
Let $f$ be a formal codegree of a complex fusion category $\mathcal{C}$.
Suppose that $\mathbb Q\subsetneq K=\mathbb Q(f)\subseteq
\mathbb Q(\zeta_p)^+$ for an odd prime $p$.
For each nontrivial character $\chi$ of $G=\operatorname{Gal}(K/\mathbb Q)$,
\begin{equation}\label{eq:fourier}
 \left|\sum_{\sigma\in G}\frac{\chi(\sigma)}{\sigma(f)}\right|
 \leq \frac{1}{\sqrt p}.
\end{equation}
\end{proposition}

\begin{proof}
\emph{The two pairs of simple objects.}
Write $D=\dim(\mathcal{C})$. Let $\mathcal{D}$ be the sphericalization of
$\mathcal{C}$, the equivariantization for the double-dual action of
$\mathbb Z/2\mathbb Z$ as in
\cite[Def.~7.21.9, Cor.~7.21.10 and Rem.~7.21.11]{EGNO}.
Each simple of $\mathcal{C}$ has two lifts interchanged by tensoring with
the nontrivial lift $\delta$ of the unit. Their spherical dimensions are
opposite, with square the squared norm of the original simple. In
particular, $\dim(\mathcal{D})=2D$.

Let $\mathcal{B}=\mathcal{Z}(\mathcal{D})$ be the Drinfeld center, whose
objects are objects of $\mathcal{D}$ equipped with a half-braiding.
Write $F_0:\mathcal{B}\to\mathcal{D}$ for the forgetful functor and $I$
for its right adjoint. For a simple $Y$ of $\mathcal{B}$, write
$d_Y=\dim_{\mathcal{B}}(Y)$ and $\theta_Y$ for its twist. Let
$S$ be the unnormalized modular matrix, $S_{\mathbf 1,Y}=d_Y$, and put
$s=S/(2D)$, $T=\operatorname{diag}(\theta_Y)$. We use the modular
convention of \cite[\S1, (1-3) and (1-10)]{DLN}. Dualizing the first
label of $S$ does not change its rows at the unit and at an
invertible object of order two.

We recall the construction in \cite[\S2, (1)--(3)]{MSY}. The sign
representation in the canonical copy of
$\operatorname{Rep}(\mathbb Z/2\mathbb Z)$ in $\mathcal{B}$
\cite[Prop.~8.23.1]{EGNO} gives an invertible $z$ with
$F_0(z)=\delta$. Its self-braiding is the identity. Thus
\begin{equation}\label{eq:sign}
 z^2\simeq\mathbf 1,\qquad d_z=-1,\qquad\theta_z=-1.
\end{equation}
Inflate an irreducible representation $E$ of codegree $f$ to
$K_0(\mathcal{D})$ along the forgetful map. It remains irreducible, and
its codegree is $2f$ by \eqref{eq:codegree}. Ostrik's induction theorem applied to $\mathcal D$
\cite[Thms.~2.5 and~2.13]{Ost3}, as in \cite[\S2, (2)]{MSY},
gives a simple summand $W=W_E$ of $I(\mathbf 1)$
with
\begin{equation}\label{eq:W}
 d_W=\frac{2D}{2f}=\frac Df,\qquad
 \theta_W=1,\qquad S_{z,W}/d_W=1.
\end{equation}
Indeed, the last scalar is the action of $F_0(z)=\delta$ on the
inflated representation \cite[Ex.~2.9 and the discussion before
Thm.~2.13]{Ost3}. This action is trivial. The induction theorem also
distinguishes the $W_E$ for distinct $E$. These identities hold for
arbitrary $D$. In particular $D/f$ is integral \cite[Cor.~2.14]{Ost3}.
All the conjugates of $f$ are positive. They are codegrees of conjugate
representations, and \eqref{eq:codegree} is a sum of absolute squares
divided by $\dim_{\mathbb C} E$ since duality induces the adjoint
in the regular representation.

Put $\lambda_Y=S_{z,Y}/d_Y$. The fusion matrix $J$ of $z$ sends
the standard basis vector $e_Y$ to $e_{zY}$, where $zY$ denotes
$z\otimes Y$. The diagonalization of the fusion matrices and the
balancing equation give
\begin{equation}\label{eq:J}
 J=s\operatorname{diag}(\lambda_Y)s^{-1},\qquad
 \lambda_Y\in\{1,-1\},\qquad
 \lambda_{zY}=\lambda_Y,\qquad \theta_{zY}=\lambda_Y\theta_Y .
\end{equation}
Indeed the monodromy of $z$ with $Y$ acts by $-\lambda_Y$, unchanged
on tensoring $Y$ with $z$ since the self-monodromy is trivial. Now
use \eqref{eq:sign}, as in \cite[\S4, (8)]{MSY}. Since $d_{zY}=-d_Y$
and simple dimensions are nonzero, every orbit of $J$ has size two.
By \eqref{eq:W} and \eqref{eq:J} the vectors
\begin{equation}\label{eq:vectors}
 u=\frac{e_{\mathbf 1}+e_z}{\sqrt2},\qquad
 v=\frac{e_W-e_{zW}}{\sqrt2}
\end{equation}
are fixed by $T^2$ and have $J$-eigenvalues $1,-1$, respectively.
The indicated rows and columns of $s$ give
\begin{equation}\label{eq:entry}
 s_{\{\mathbf 1,z\},\{W,zW\}}=\frac1{2f}
 \begin{pmatrix}1&-1\\1&-1\end{pmatrix},
 \qquad \langle u,sv\rangle=\frac1f .
\end{equation}

\emph{The local action.}
Let $N$ be the order of $T$. The two Gauss sums of the center
equal $\dim(\mathcal D)=2D$. Thus its canonical modular representation
$\rho$ sends $w$ to $s$ and $n(1)$ to $T$ \cite[\S1.4]{NS10}.
It factors through $\operatorname{SL}_2(\mathbb Z/N\mathbb Z)$, with
entries in $\mathbb Q(\zeta_N)$. For a unit $c$ modulo $N$ let
$\sigma_c(\zeta_N)=\zeta_N^c$. By
\cite[Thm.~II(i)--(iv), (4-4) and Rem.~4.5]{DLN},
\begin{equation}\label{eq:galois}
 G_c=\rho(h(c))=\sigma_c(s)s^{-1},\qquad
 G_cs=\sigma_c(s)=sG_c^{-1},
\end{equation}
where $G_c$ is a signed permutation matrix. In particular $s$ is
unitary, since it is symmetric and $\overline{s}=G_{-1}s=s^3=s^{-1}$.
As $T$ is also unitary, $\rho$ is unitary.
Applying $\sigma_c$ to \eqref{eq:J} shows $G_cJ=JG_c$, because $J$
and $\operatorname{diag}(\lambda_Y)$ have rational entries.

By \eqref{eq:entry}, $K\subseteq\mathbb Q(\zeta_N)$, since the two
factors $1/\sqrt2$ combine to $1/2$. The prime $p$ ramifies in $K$,
so $p\mid N$. Write $N=p^\nu M$ with $(p,M)=1$. By \eqref{eq:sign},
$M$ is even. Restrict $\rho$ to the factor
$\operatorname{SL}_2(R)$, $R=\mathbb Z/p^\nu\mathbb Z$, in the
Chinese remainder decomposition. Its upper unipotents act by powers
$T^j$ with $j\equiv0\bmod M$. Thus both $u$ and $v$ are $U$-fixed.

For $a\in R^\times$ write $G_a$ using its lift $c$ equal to $1$ modulo
$M$ and $a$ modulo $p^\nu$. Denote the restriction of $\sigma_c$ to
$K$ by $\tau_a$. The map $a\mapsto\tau_a$ is onto $G$ since
$K\subseteq\mathbb Q(\zeta_p)$. From \eqref{eq:entry} and
\eqref{eq:galois} we get
\begin{equation}\label{eq:orbit}
 \langle G_a u,sv\rangle
 =\langle u,sG_a v\rangle=\tau_a^{-1}(1/f),\qquad
 \langle u,G_a sv\rangle=\tau_a(1/f).
\end{equation}
Every $G_a u$ is a unit vector on a single $J$-pair, with equal
coordinates up to a common sign. Here we used that $G_a$ is a signed permutation commuting with
the fixed-point-free involution $J$. If two such supports meet, the
vectors agree up to sign. By positivity and \eqref{eq:orbit} they
then correspond to the same embedding of $K=\mathbb Q(f)$. The same
argument works for $G_a v$, with opposite coordinates on its pair.
Thus, separately for $u$ and $v$, different embeddings give
disjoint supports. We do not need the converse or a choice of one
representative in each fiber.

\emph{Projection and the estimate.}
For a character $\chi$ of $G$, the orthogonal projection onto the
$\chi\circ\tau$ eigenspace of the local torus is
\begin{equation}\label{eq:projection}
 Q_\chi=\frac1{|R^\times|}\sum_{a\in R^\times}
               \overline{\chi(\tau_a)}G_a .
\end{equation}
Write $e=[K:\mathbb Q]$. Each of the $e$ fibers of $\tau$ contributes
a vector of norm at most $1/e$ to $Q_\chi u$, and these contributions
are orthogonal. The same holds for $v$. Therefore
\begin{equation}\label{eq:projected}
 \|Q_\chi u\|^2\leq 1/e,\qquad \|Q_\chi v\|^2\leq 1/e .
\end{equation}
The torus normalizes $U$, so both projections preserve $U$-invariants.
Also $Q_\chi s=sQ_{\overline\chi}$ by \eqref{eq:galois}.
The global operator $s$ is the product of the local Weyl operator
and a unitary operator on the other factor commuting with the local
action. For $\chi\ne1$, Lemma~\ref{lem:local} thus gives
\begin{equation}\label{eq:endFourier}
 \begin{aligned}
 \frac1e\left|\sum_{\sigma\in G}
        \frac{\overline{\chi(\sigma)}}{\sigma(f)}\right|
 &=|\langle u,Q_\chi sv\rangle|
  =|\langle Q_\chi u,sQ_{\overline\chi}v\rangle|\\
 &\leq\|Q_\chi u\|\,\|PsQ_{\overline\chi}v\|\\
 &\leq\frac{\|Q_\chi u\|\,\|Q_{\overline\chi}v\|}{\sqrt p}
 \leq\frac1{e\sqrt p}.
 \end{aligned}
\end{equation}
Replacing $\chi$ by its conjugate proves \eqref{eq:fourier}.
\end{proof}

\section{Equality of the trace bounds}\label{sec:periods}

Keep the hypotheses and notation of Proposition~\ref{prop:order}.
Set $\zeta=\zeta_p$, and let $H$ be the subgroup of
$\mathbb F_p^\times$ fixing $F$ under $t:\zeta\mapsto\zeta^t$.
Its order $h=(p-1)/r$ is even since $-1\in H$.
For a coset $C\in\mathbb F_p^\times/H$ define the Gaussian period
$\eta_C=\sum_{t\in C}\zeta^t$.

\begin{proposition}\label{prop:period}
For $\alpha=p/\Delta$ we have
\begin{equation}\label{eq:equality}
 \operatorname{Tr}_{F/\mathbb Q}(\alpha^2)=p(h+1),
 \qquad \alpha=h-\eta_{C_0}
\end{equation}
for a single coset $C_0$ of $H$.
\end{proposition}

\begin{proof}
Write $\operatorname{Tr}_F$ for $\operatorname{Tr}_{F/\mathbb Q}$ and
$G=\operatorname{Gal}(F/\mathbb Q)$. For a character $\chi$ of $G$
put $\widehat\alpha(\chi)=\sum_{\sigma\in G}\chi(\sigma)\sigma(\alpha)$.
By \eqref{eq:alpha}, $\widehat\alpha(1)=p$.
Proposition~\ref{prop:Fourier} with $f=\Delta$ shows that
$|\widehat\alpha(\chi)|\leq\sqrt p$ for every $\chi\ne1$.
Parseval's identity on $G$ gives
\begin{equation}\label{eq:upper}
 \operatorname{Tr}_F(\alpha^2)
 =\frac1r\sum_{\chi\in\widehat G}|\widehat\alpha(\chi)|^2
 \leq\frac{p^2+(r-1)p}{r}=p(h+1).
\end{equation}

The periods form an integral basis of $\mathcal{O}_F$.
Indeed, $\zeta,\zeta^2,\ldots,\zeta^{p-1}$ form an integral basis
of $\mathbb Q(\zeta)$ permuted by $H$. Its orbit sums give the
invariants. As in \cite[Lem.~3.1, (6)]{MSY},
\begin{equation}\label{eq:periods}
 \sum_C\eta_C=-1,\qquad
 \operatorname{Tr}_F(\eta_C)=-1,\qquad
 \operatorname{Tr}_F(\eta_C\eta_B)=p\delta_{C,B}-h .
\end{equation}
For the last identity, the full cyclotomic trace of $\zeta^j$ is
$p\mathbf 1_{p\mid j}-1$. There are $h\delta_{C,B}$ pairs
$(t,u)\in C\times B$ with $t+u=0$ since $-1\in H$. Divide the
full trace by $h$.

Write $\alpha=\sum_C a_C\eta_C$, $a_C\in\mathbb Z$. By
\eqref{eq:alpha} and \eqref{eq:periods}, $\sum_Ca_C=-p$.
Set $m_C=a_C+h$. Then $\sum_Cm_C=-1$, and
\begin{equation}\label{eq:lower}
 \operatorname{Tr}_F(\alpha^2)
 =p\sum_C a_C^2-hp^2
 =p\left(h+\sum_C m_C^2\right)\geq p(h+1).
\end{equation}
Comparing \eqref{eq:upper} and \eqref{eq:lower} yields
$\sum_Cm_C^2=1$. Exactly one $m_C$ equals $-1$ and the others
vanish. Using $\sum_C\eta_C=-1$ gives \eqref{eq:equality}.
\end{proof}

\Needspace{6\baselineskip}
\begin{corollary}\label{cor:h}
We have $h=2$, $p=2r+1$, $F=\mathbb Q(\zeta_p)^+$ and
$\Delta=p/(4\sin^2(\pi/p))$.
\end{corollary}

\begin{proof}
Write $h=2k$. Each coset $C$ is a union of $k$ disjoint pairs
$\{t,-t\}$. By Proposition~\ref{prop:period}, the $r$ conjugates of
$\alpha$ have the form
\begin{equation}\label{eq:pairs}
 h-\eta_C=\sum_{\{t,-t\}\subset C}
        (1-\zeta^t)(1-\zeta^{-t}).
\end{equation}
Each summand is positive. Across all the cosets their product is
$\prod_{t=1}^{p-1}(1-\zeta^t)=p$. Applying the arithmetic--geometric
mean inequality in each coset and multiplying, we obtain
\begin{equation}\label{eq:agm}
 p=N_{F/\mathbb Q}(\alpha)=\prod_C(h-\eta_C)\geq k^r p^{1/k}.
\end{equation}
If $k\geq2$, then $k^{k/(k-1)}>k+1$. This is immediate for $k=2$,
and for $k\geq3$ it follows from $(1+1/k)^{k-1}<\exp(1)<3$.
Since $r\geq2$ and $k\geq2$, we would have
\begin{equation}\label{eq:contradiction}
 p\geq k^{rk/(k-1)}>(1+k)^r
 \geq 1+rk+\binom r2 k^2\geq 1+2rk=p .
\end{equation}
Thus $k=1$ and $H=\{1,-1\}$.

Finally, $\Delta$ is the largest of its conjugates. For every $X$,
the absolute value of each conjugate of $d_X$ is at most the spectral
radius $d_X$ of its fusion matrix. Hence $\alpha$ is the least of the
numbers $2-\zeta^t-\zeta^{-t}=4\sin^2(\pi t/p)$, giving
\eqref{eq:fpvalue}.
\end{proof}

\section{Recovery of the category}\label{sec:category}

\begin{proof}[Proof of Theorem~\ref{thm:fp}]
Proposition~\ref{prop:order} and Corollary~\ref{cor:h} give all the
numerical assertions. It remains to identify the based ring, including
its basis, and then the tensor category.

\emph{The basis.}
For each integer $j\geq0$ put $b_j=\sum_{t=-j}^{j}\zeta^t$.
For $0\leq j<r$ these are positive elements of $\mathcal{O}_F$ in
the distinguished real embedding. We have
\begin{equation}\label{eq:bj}
 b_j=\frac{\sin((2j+1)\pi/p)}{\sin(\pi/p)},\qquad
 (1-\zeta)b_j=\zeta^{-j}-\zeta^{j+1}.
\end{equation}
The $2r$ exponents $-j,j+1$ for $0\leq j<r$ are all distinct modulo
$p$. Consequently, for $0\leq i,j<r$ the cyclotomic trace of
$(\zeta^{-i}-\zeta^{i+1})(\zeta^j-\zeta^{-j-1})$ is
$2p\delta_{ij}$. Since $\Delta=p/((1-\zeta)(1-\zeta^{-1}))$, we get
\begin{equation}\label{eq:bjorth}
 \operatorname{Tr}_{F/\mathbb Q}(b_i b_j/\Delta)=\delta_{ij}.
\end{equation}
Expand each $b_i$ in the orthonormal integral basis of
Proposition~\ref{prop:order}. Its coefficients are integers whose
squares sum to $1$, so $b_i=\pm d_X$ for a unique $X$. Positivity
gives the plus sign. Orthogonality in \eqref{eq:bjorth} now identifies
the entire basis.

The Laurent polynomial product gives
$b_i b_j=\sum_{\ell=|i-j|}^{i+j}b_\ell$ before truncation.
Since $b_r=0$ and $b_{p-1-\ell}=-b_\ell$ for $0\leq\ell\leq p-1$,
the terms above $r$ cancel their reflected terms. We obtain
\begin{equation}\label{eq:fusion}
 b_i b_j=\sum_{\ell=|i-j|}^{\min(i+j,\,p-2-i-j)} b_\ell
 \qquad (0\leq i,j<r).
\end{equation}

\emph{Tensor equivalence.}
We use the product argument of Etingof and Ostrik
\cite[Rem.~A.4(iii)]{EO22} for their ring $\widetilde K_{r-1}$.
Let $L=p-2$. Recall that the $\mathrm{SU}(2)_L$ based ring has
basis $V_0,\ldots,V_L$, with
\begin{equation}\label{eq:su2}
 V_iV_j=\sum_{\substack{|i-j|\leq t\leq\min(i+j,\,2L-i-j)\\
                         t\equiv i+j\pmod{2}}} V_t .
\end{equation}
Thus \eqref{eq:fusion} identifies $b_j$ with $V_{2j}$.
The class $V_L$ is invertible of order two and sends $V_i$ to
$V_{L-i}$. Since $L$ is odd, this exchanges the even and odd labels.
It follows that
$\mathcal{C}\boxtimes\operatorname{Vec}_{\mathbb Z/2\mathbb Z}$ has
the full based ring \eqref{eq:su2}. Here the second factor is the
category of $\mathbb Z/2\mathbb Z$-graded vector spaces, and its
nontrivial simple maps to $V_L$.

The Kazhdan--Wenzl classification, in the formulation of
\cite[Thm.~5.1, p.~448]{FMR}, gives a tensor equivalence of this product
with a category of type $\mathfrak{sl}_2$ at a primitive $2p$-th root
of unity, possibly twisted by a normalized $3$-cocycle of the grading
group $\mathbb Z/2\mathbb Z$. This theorem only requires a fusion
category with the specified fusion rules.

By \eqref{eq:fusion}, $b_1^2$ contains $b_1$, even when $p=5$,
and $b_1$ generates every basis element. All simples are self-dual.
Thus $\mathcal{C}_{\mathrm{ad}}=\mathcal{C}$, and the adjoint subcategory
of the product is $\mathcal{C}\boxtimes\operatorname{Vec}$.
On the other side the adjoint subcategory is precisely the even part,
by \eqref{eq:su2}. The cocycle restricts trivially to this part.
This gives a Galois conjugate of $T_p$. Indeed, the primitive
$2p$-th roots form a single Galois orbit, and conjugating the
Temperley--Lieb presentation transports both the parameter and the
negligible ideal.
\end{proof}

\begin{corollary}\label{cor:any-codegree}
Let $f$ be any formal codegree of a complex fusion category $\mathcal{C}$.
Suppose $e=[\mathbb Q(f):\mathbb Q]$ and $N(f)=p^b$ for a prime $p$
and an integer $0<b<e$. Then $p=2e+1$, $b=e-1$, and $\mathcal{C}$ is
tensor equivalent to a Galois conjugate of $T_p$.
\end{corollary}

\begin{proof}
The norm condition makes $f$ indivisible. By Corollary~\ref{cor:maximal},
the Frobenius--Perron character identifies $K_0(\mathcal{C})$ with
$\mathcal{O}_{\mathbb Q(f)}$. After extending scalars to $\mathbb C$,
the irreducible characters are exactly the embeddings of this field
composed with the Frobenius--Perron character. Thus $f$ is a conjugate
of $\Delta$ by \eqref{eq:codegree}. Apply Theorem~\ref{thm:fp}.
\end{proof}

\section{The boundary case and its character fields}\label{sec:boundary}

We now consider $a=d$. We retain the notation $D=\dim(\mathcal{C})$,
$\Delta=\operatorname{FPdim}(\mathcal{C})$ and $d=[\mathbb Q(D):\mathbb Q]$
of Section~\ref{sec:introduction}. In this part $N(D)=p^d$ and $D\ne p$.
The restriction to $D\ne p$ removes the case treated by the Main
Theorem of \cite[\S5]{MSY}.

\Needspace{10\baselineskip}
\begin{theorem}\label{thm:boundary}
Let $\mathcal{C}$ be a complex fusion category whose global dimension
$D$ has degree $d$ and norm $p^d$ for a prime $p$. If $D\ne p$, then
\begin{equation}\label{eq:boundary-main}
 p=2d+1,\qquad |\operatorname{Irr}(\mathcal{C})|=d+2,\qquad
 \mathbb Q(D)=\mathbb Q(\Delta)=\mathbb Q(\zeta_p)^+ .
\end{equation}
Moreover, $D$ is a Galois conjugate of
$\Delta=p/(4\sin^2(\pi/(2p)))$. The rational Grothendieck algebra
is the product of $\mathbb Q(\zeta_p)^+$ and the quadratic subfield
of $\mathbb Q(\zeta_p)$. The codegrees on the second factor equal $p$.
\end{theorem}

Two additional arguments are required. First, the two vectors supported
on the unit and the sign object in Section~\ref{sec:fourier} give
simultaneous bounds for the global dimension and the formal codegrees.
Second, the self-duality of the Grothendieck ring for its coefficient
trace imposes a restriction on the number of rational simple components.
The second component will bound the size of the first.

\begin{lemma}\label{lem:boundary-integers}
Let $\mathcal{C}$ be a complex fusion category with $D\ne p$,
$N(D)=p^d$ and $d=[\mathbb Q(D):\mathbb Q]$, where $p$ is prime.
Then $2\leq d\leq r<p$, where $r$ is its rank. The numbers $p/D$ and
$p/\Delta$ are nonrational totally positive units. For every irreducible
representation $E$ of the complexified Grothendieck ring, $p/f_E$ is
a totally positive algebraic integer.
\end{lemma}

\begin{proof}
By \cite[Thm.~2.3 and Rem.~2.5]{ENO}, $D$ is totally positive, so
$D\ne p$ and the norm condition imply $d>1$. Since $D$ is a
$d$-number \cite[Cor.~1.4]{Ost}, each quotient $D/\sigma(D)$ is a
unit. Their product over the $d$ embeddings is $(D/p)^d$, so $p/D$
is a unit. Now $p/f_E=(p/D)(D/f_E)$ is integral by
\cite[Cor.~2.14]{Ost3} and totally positive by
\eqref{eq:central-codegree}.

For a simple $X$, use the spherical lift of dimension $q_X$ from
the proof of Theorem~\ref{thm:main}. The numbers $(p/D)q_X^2$
are totally positive algebraic integers summing to $p$. In a common
number field their average traces are at least one by the
arithmetic--geometric mean inequality. The inequality is strict
for the unit object since $p/D$ is irrational. Thus $r<p$.
The character argument preceding \eqref{eq:degree} gives $d\leq r$.

The same norm divisibility as in \eqref{eq:compositum}, now with
$a=d$, gives $N(\Delta)=p^b$ with
$0<b\leq[\mathbb Q(\Delta):\mathbb Q]$. Suppose the inequality is
strict. Then $\Delta$ is indivisible. The proof of
Theorem~\ref{thm:fp} through \eqref{eq:fusion} gives the simple
basis $b_0,\ldots,b_{r-1}$ of $\mathcal O_{\mathbb Q(\Delta)}$.
We show directly that $D$ must then be conjugate to $\Delta$.

By \eqref{eq:fusion}, multiplication by $b_{r-1}$ sends $b_0$ to
$b_{r-1}$ and $b_j$ to $b_{r-1-j}+b_{r-j}$ for $1\le j<r$.
Its matrix is a path in the order $0,r-1,1,r-2,\ldots$ with a
single loop at the last vertex. In the sphericalization $\mathcal D$,
choose a lift of each simple, using the unit over $b_0$. Each lift
is self-dual, since its dual lies over the same simple and has the
same nonzero dimension. The central sign class $[\delta]$ swaps the lifts in each pair.
Thus the chosen lifts form a basis of $K_0(\mathcal D)/([\delta]+1)$.
Multiplication by the lift of $b_{r-1}$ gives the same path with signs,
since the products downstairs are multiplicity-free. Its matrix is
symmetric by self-duality. Indeed, it is the restriction of the full
fusion matrix to the differences of paired lifts, an orthogonal basis
of equal lengths for the $(-1)$-eigenspace of $[\delta]$.

The spherical dimension character descends to this quotient.
Its vector is an eigenvector with unit coordinate $1$. Negate the
matrix if necessary to make the loop positive, then conjugate by a
diagonal sign matrix fixing the first coordinate to make successive
edges positive. The transformed eigenvector still has first entry
$1$ and sum of squares $D$. Each eigenspace of the unsigned path
matrix is one-dimensional by the recurrence along the path.
By \eqref{eq:matrix-orth}, the conjugates of $(b_j)_j$ give a full
eigenbasis with first entry $1$. Hence $D$ is conjugate to $\Delta$,
contradicting $N(D)=p^d$ and $b<[\mathbb Q(\Delta):\mathbb Q]$.

Thus $p/\Delta$ is an algebraic integer of norm one. A rational
$\Delta$ would equal $p$, and \cite[Prop.~8.24]{ENO} would give $D=p$.
\end{proof}

Write $R_0=K_0(\mathcal{C})$, and let $\tau$ be the coefficient of the
tensor unit. Let $i$ index the Galois orbits of the irreducible
characters of $\mathbb C\otimes R_0$. Choose a representative $\chi_i$
of degree $n_i$, let $K_i$ be its field of values on the simple basis,
and put $e_i=[K_i:\mathbb Q]$. Let $f_i$ be its formal codegree and put
\begin{equation}\label{eq:weights}
 \beta_i=p/f_i,\qquad \lambda_i=\operatorname{Tr}_{K_i/\mathbb Q}(\beta_i).
\end{equation}
The bilinear form $\tau(xy)$ has dual bases $[X]$ and $[X^*]$.
Multiplying \eqref{eq:central-codegree} by $x$ and taking the
unit coefficient gives $\tau(\varepsilon_E x)=\chi_E(x)/f_E$.
Summing over the blocks and grouping conjugate characters gives
\begin{equation}\label{eq:trace-decomp}
 \tau(x)=\sum_i\operatorname{Tr}_{K_i/\mathbb Q}
               \left(\frac{\chi_i(x)}{f_i}\right),\qquad
 \sum_i n_i\lambda_i=p
 \quad(x\in\mathbb Q\otimes R_0).
\end{equation}

\begin{lemma}\label{lem:tame}
Let $\mathcal{C}$ be a complex fusion category with $D\ne p$ and
$N(D)=p^{[\mathbb Q(D):\mathbb Q]}$, where $p$ is prime.
All the character fields $K_i$ and the field $\mathbb Q(D)$
are contained in $\mathbb Q(\zeta_p)$. For every $i$, the element
$\beta_i$ in \eqref{eq:weights} is a unit, and $0<\lambda_i<p$.
\end{lemma}

\begin{proof}
By \cite[Thm.~8.51]{ENO}, applied also to the sphericalization,
each $K_i$ and the field of the $q_X$ are cyclotomic subfields.
Fix a prime $\ell\ne p$ and a prime above it in a common cyclotomic
field. Every inertia element $\sigma$ fixes the $q_X$. Indeed, if it moved
the spherical dimension character, orthogonality with its conjugate,
grouping the two lifts of each simple, would give
$2\sum_Xq_X\sigma(q_X)=0$. Cancel $2$ in characteristic zero,
also when $\ell=2$. Reduction at the chosen prime would give
$D\equiv0$, impossible since $N(D)=p^d$.
The orthogonality follows by evaluating \eqref{eq:central-codegree}
for the spherical dimension character on the distinct conjugate
character. Sphericality gives the same dimension on dual objects.

For an ordinary character, Theorem~\ref{thm:different} and
Lemma~\ref{lem:boundary-integers} give
$\mathfrak D_{K_i}\mid(f_i)\mid(p)$ in $\mathcal O_{K_i}$. Hence
$K_i$ is also unramified at every $\ell\ne p$.

It follows that all the fields in the assertion are unramified away
from $p$. Each $e_i$ is at most $r$ since the $e_i$ distinct
conjugate characters occur in a semisimple algebra of dimension $r$.
Also $d\le r<p$ by Lemma~\ref{lem:boundary-integers}. A cyclotomic subfield unramified
away from $p$ lies in a $p$-power cyclotomic field, by taking
invariants under the inertia factors at the other primes.
Since $p$ is odd, the kernel of reduction from
$(\mathbb Z/p^m\mathbb Z)^\times$ to $\mathbb F_p^\times$ is a
$p$-group and must act trivially. This proves the asserted containment.

In particular, $p$ is totally ramified in $K_i$. Writing $\mathfrak p_i$
for its prime above $p$, we have
$\lambda_i\equiv e_i\beta_i\bmod\mathfrak p_i$.
For the Frobenius--Perron character, $\beta_i$ is a unit, so this
trace is nonzero modulo $p$. This rules out a single orbit by
\eqref{eq:trace-decomp}, since that character has degree one.
Positivity in \eqref{eq:trace-decomp} now gives $0<\lambda_i<p$
for every $i$. Thus $\beta_i$ is a unit at $\mathfrak p_i$.
Theorem~\ref{thm:different} gives $f_i\in\mathcal O_{K_i}$.
Since $f_i\beta_i=p$,
$\beta_i$ is a unit everywhere.
\end{proof}

\section{There are exactly two character orbits}\label{sec:two}

\begin{proposition}\label{prop:two}
Let $\mathcal{C}$ be a fusion category over $\mathbb C$ with
$N(D)=p^{[\mathbb Q(D):\mathbb Q]}$ and $D\ne p$ for a prime $p$.
Then $K_0(\mathcal{C})$ is commutative. There are exactly two Galois
orbits of irreducible characters. Under the two evaluation maps,
\begin{equation}\label{eq:gluing}
 K_0(\mathcal{C})\simeq
 \{(x,y)\in\mathcal{O}_{K_1}\times\mathcal{O}_{K_2}:
       x\bmod\mathfrak p_1=y\bmod\mathfrak p_2\ \text{in }\mathbb F_p\}.
\end{equation}
\end{proposition}

\begin{proof}
\emph{The local trace form.}
Each rational simple component has center $K_i$ and degree $n_i$
over its center. Indeed, after scalar extension to an algebraic
closure, the central idempotents of \eqref{eq:central-codegree} in that
component are permuted transitively with stabilizer the subgroup
fixing $\chi_i$. The trace in \eqref{eq:trace-decomp} uses the reduced
matrix trace on this component.

By Lemma~\ref{lem:tame}, the completions at $p$ of these centers are
totally and tamely ramified of degrees $e_i$. We consider a common finite
unramified extension $L/\mathbb Q_p$ splitting the simple algebras
over their respective centers after base change. Such an extension
exists by \cite[Ch.~XII, \S1, Thm.~1, p.~181]{Serre}. Indeed, an unramified
extension of each completed center is obtained by adjoining the
unramified extension of $\mathbb Q_p$ of the same degree. We may therefore choose a common multiple of the splitting degrees.

Write $A=\mathcal{O}_L$, $k=A/pA$, $L_i=K_i\otimes_{\mathbb Q}L$,
and $A_i=\mathcal{O}_{L_i}$, with maximal ideal $\mathfrak m_i$.
Each $L_i$ is a field with residue field $k$, by total ramification
of the completed center and unramifiedness of $L$. After splitting,
\eqref{eq:trace-decomp} reads
\[
 \tau_L((x_i)_i)=\sum_i\operatorname{Tr}_{L_i/L}
                        \bigl(\operatorname{tr}(x_i)/f_i\bigr).
\]
Indeed, over an algebraic closure there is one matrix trace for
each embedding of $K_i$, so no Schur index occurs.
Put $R_A=A\otimes_{\mathbb Z}R_0$.
In each $L_i^{n_i}$ choose a full $A_i$-lattice $M_i$ and replace it by
the $A_i$-span of $R_A M_i$. This is a full lattice, since $R_A$ is
finite over $A$ and contains the unit. It is stable under $R_A$.
Using bases of these lattices we obtain
\begin{equation}\label{eq:orders}
 R_A=A\otimes_{\mathbb Z}R_0\ \subseteq\
 \Lambda=\bigoplus_i M_{n_i}(A_i).
\end{equation}

For the pairing $\tau(xy)$ write $M^\#$ for the $A$-dual of a lattice
$M$ in the split algebra. We have $R_A^\#=R_A$ by the simple basis.
Since $f_i$ is $p$ times a unit and the field different has exponent
$e_i-1$ by tame ramification, the dual of $A_i$ for the weighted
trace in \eqref{eq:trace-decomp} is $f_i\mathfrak m_i^{1-e_i}
=\mathfrak m_i$. Matrix units thus give
\begin{equation}\label{eq:dual-local}
 \Lambda^\#=\bigoplus_i M_{n_i}(\mathfrak m_i)
 \subseteq R_A\subseteq\Lambda .
\end{equation}
In particular $p\Lambda\subseteq\Lambda^\#$.

\emph{Reduction.}
The form $p\tau(xy)$ modulo $p$ induces a nondegenerate pairing on
$V=\Lambda/\Lambda^\#=\bigoplus_i M_{n_i}(k)$, given by
\begin{equation}\label{eq:residue}
 (\bar x,\bar y)\longmapsto
 \sum_i\bar\lambda_i\operatorname{tr}(\bar x_i\bar y_i).
\end{equation}
Indeed, representatives of all matrix entries in the residue field
can be lifted in $A$, and $\bar\lambda_i$ is the nonzero reduction
of \eqref{eq:weights}. The subalgebra $B=R_A/\Lambda^\#$ satisfies
$B^\perp=B$. For a lift $x\in\Lambda$, orthogonality to $B$ means
$\tau(xR_A)\subseteq A$, or equivalently $x\in R_A$.
Consequently
\begin{equation}\label{eq:half}
 \dim_k B=\tfrac12\sum_i n_i^2,\qquad
 \sum_i\bar\lambda_i\operatorname{tr}(b_i)=0\quad (b\in B).
\end{equation}
The second assertion follows by pairing with the identity.

Extend scalars to an algebraic closure of $k$.
Let $S_j$ run over the distinct simple constituents of the coordinate
modules of dimensions $n_i$ restricted to $B$, and let $m_{ij}$
be their composition multiplicities. In the semisimple quotient of $B$, take an element which is a rank-one
idempotent on the $S_j$-block and zero on the others. Choose any
preimage in $B$. Traces are additive
along a composition series, so \eqref{eq:half} gives
\begin{equation}\label{eq:mult}
 0<\sum_i\lambda_i m_{ij}\equiv0\pmod p,\qquad
 \sum_j(\dim S_j)\sum_i\lambda_i m_{ij}=\sum_i n_i\lambda_i=p .
\end{equation}
There is just one such constituent and its dimension is one.
In bases respecting composition series, all coordinate matrices are
upper triangular with the same scalar along all diagonals. Hence
\begin{equation}\label{eq:two}
 \tfrac12\sum_i n_i^2\leq 1+\tfrac12\sum_i n_i(n_i-1),
 \qquad\text{so}\qquad \sum_i n_i\leq2 .
\end{equation}
Lemma~\ref{lem:tame} already gave at least two orbits. Both are
therefore linear, and the ring is commutative.

\emph{The integral order.}
In the two field factors the order at $p$ has equal reductions
by the diagonal description above. This descends to $\mathbb F_p$
because reduction embeds into $k$. Globally the absolute determinant
of $\tau(xy)$ on $\mathcal{O}_{K_1}\times\mathcal{O}_{K_2}$ is
$\prod_{i=1}^2 p^{e_i-1}/p^{e_i}=p^{-2}$, using tame ramification
and the unit property. The determinant on $R_0$ is a sign.
Its index in the product is therefore $p$, the same as the index
of the right hand side of \eqref{eq:gluing}. This proves equality.
\end{proof}

\section{Simultaneous Fourier bounds}\label{sec:simultaneous}

Use the group of the compositum
\begin{equation}\label{eq:commonfield}
 F=\mathbb Q(D,f_E:E\text{ irreducible}),\qquad
 m=[F:\mathbb Q],\qquad G=\operatorname{Gal}(F/\mathbb Q).
\end{equation}
By Lemma~\ref{lem:tame} and reality, $F\subseteq\mathbb Q(\zeta_p)^+$.
For $\gamma\in F$ write
$\widehat\gamma_F(\chi)=\sum_{\sigma\in G}\chi(\sigma)\sigma(\gamma)$.

\begin{proposition}\label{prop:simultaneous}
Let $\mathcal{C}$ be a complex fusion category with
$N(D)=p^{[\mathbb Q(D):\mathbb Q]}$ and $D\ne p$ for a prime $p$.
For each nontrivial character $\chi$ of the group in \eqref{eq:commonfield},
\begin{equation}\label{eq:joint}
 \sum_{E\ \mathrm{irreducible}}
   |\widehat{(p/f_E)}_F(\chi)|^2\leq pm,\qquad
 |\widehat{(p/D)}_F(\chi)|^2\leq p.
\end{equation}
Also $|\widehat{(p/f_E)}_F(\chi)|^2\leq p$ for each $E$ for which
$\mathbb Q(f_E)=F$.
\end{proposition}

\begin{proof}
Use the matrices and local torus in the proof of
Proposition~\ref{prop:Fourier}. Put
\begin{equation}\label{eq:jointvectors}
 x_\pm=(e_{\mathbf1}\pm e_z)/\sqrt2,\qquad
 v_E=(e_{W_E}-e_{zW_E})/\sqrt2 ,
\end{equation}
where $W_E$ is the simple object of \eqref{eq:W}.
The $W_E$ are distinct by the induction construction
\cite[\S2, (2)]{MSY}. They have positive dimensions whereas their
$z$-translates have negative dimensions. Thus the $v_E$ are orthonormal.
All vectors in \eqref{eq:jointvectors} are fixed by the local upper
unipotent group $U$. In addition to \eqref{eq:entry}, we have
\begin{equation}\label{eq:signed}
 \langle x_+,s v_E\rangle=1/f_E,\qquad
 \langle x_-,s x_-\rangle=1/D .
\end{equation}
For the latter use the submatrix with both indices in
$\{\mathbf1,z\}$, equal to
$\bigl(\begin{smallmatrix}1&-1\\-1&1\end{smallmatrix}\bigr)/(2D)$.
In particular $F\subseteq\mathbb Q(\zeta_N)$ and $p\mid N$.
Here $D$ need not be a formal codegree of $\mathcal{C}$. The second
identity in \eqref{eq:signed} replaces such an assumption.

Let $\tau_a$ now denote the restriction to $F$ of the local
automorphism from \eqref{eq:orbit}. The supports of $G_a x_+$ and
$G_a x_-$ are the same two-element set. If two such sets for $a,b$
intersect, they coincide. For each sign the two vectors then agree
up to a sign since $G_a$ commutes with $J$. Pairing the plus vectors
against $s v_E$ and the minus vectors against $s x_-$, we recover
$\tau_a^{-1}(1/f_E)$ and $\tau_a^{-1}(1/D)$, respectively, as in
\eqref{eq:orbit}. Total positivity removes both signs. Hence
$\tau_a=\tau_b$ on the whole compositum. The projection argument of
\eqref{eq:projected} gives
\begin{equation}\label{eq:jointproj}
 \|Q_\chi x_\pm\|^2\leq1/m,\qquad
 \|Q_\chi v_E\|^2\leq 1/[\mathbb Q(f_E):\mathbb Q].
\end{equation}
The second estimate just uses disjointness over distinct restrictions
to $\mathbb Q(f_E)$.

By \eqref{eq:galois} and \eqref{eq:signed} we have
\begin{equation}\label{eq:jointentry}
 \langle v_E,sQ_\chi x_+\rangle
  =\frac{1}{pm}\widehat{(p/f_E)}_F(\chi),\qquad
 \langle x_-,sQ_\chi x_-\rangle
  =\frac{1}{pm}\widehat{(p/D)}_F(\chi).
\end{equation}
Here $c$ is the lift of $a$ equal to $1$ modulo $M$. By symmetry
of $s$ and $sG_a=\sigma_{c^{-1}}(s)$, the change of variable
$\sigma=\tau_a^{-1}$ in \eqref{eq:projection} gives the weight
$\chi(\sigma)$ in both sums.
By Lemma~\ref{lem:local}, $\|PsQ_\chi x_\pm\|^2\leq1/(pm)$.
Bessel's inequality for the $v_E$ proves the first bound of
\eqref{eq:joint}. For the second, project the left vector $x_-$
onto the $\overline\chi$-space before applying Cauchy--Schwarz,
as in \eqref{eq:endFourier}. This gives an extra factor $1/m$
in the squared bound. The same applies with $v_E$ when $f_E$
generates $F$.
\end{proof}

We give the arithmetic content of the estimates. If $K\subseteq
\mathbb Q(\zeta_p)$ has degree $l>1$, put
$H_K=\operatorname{Gal}(\mathbb Q(\zeta_p)/K)$ and $h_K=(p-1)/l$.
For its periods $\eta_C$ the version of \eqref{eq:periods} with
complex conjugation holds even when $K$ is not real, since the
trace calculation now counts pairs with $t-u=0$. Thus for
$y=\sum_C b_C\eta_C\in\mathcal{O}_K$,
\begin{equation}\label{eq:complexperiod}
 \begin{aligned}
 \operatorname{Tr}_{K/\mathbb Q}(y\bar y)
 &=p\sum_C b_C^2-h_K\left(\sum_C b_C\right)^2\\
 &=\sum_C b_C^2+h_K\sum_{B<C}(b_B-b_C)^2,\\
 V_K(y)&:=\sum_{\sigma:K\hookrightarrow\mathbb C}
   \left|\sigma(y)-\operatorname{Tr}_{K/\mathbb Q}(y)/l\right|^2
   =\frac p l\sum_{B<C}(b_B-b_C)^2 .
 \end{aligned}
\end{equation}
Thus $V_K$ is the sum of squared deviations from the mean. Use
any ordering of the cosets. If $y$ is irrational, the integers
$b_C$ are not all equal. At least $l-1$ unordered pairs differ.
Equality in the sum of squared differences requires one exceptional
coefficient differing by one from the others. Indeed if the minimum
occurs $j$ times there are at least $j(l-j)\geq l-1$ differing pairs.
This is the variance argument of \cite[Lem.~3.1]{MSY}.

\begin{corollary}\label{cor:simultaneous}
Let $\mathcal{C}$ be a complex fusion category with
$N(D)=p^{[\mathbb Q(D):\mathbb Q]}$ and $D\ne p$ for a prime $p$.
Then
the first orbit, chosen to contain the Frobenius--Perron character,
has $K_1=F=\mathbb Q(D)=\mathbb Q(\Delta)$ and size $d$. All
codegrees on the second orbit equal $p$. Each of $p/\Delta$ and
$p/D$ is of the form $c+\epsilon\eta_C$ with $c\in\mathbb Z$,
$\epsilon\in\{1,-1\}$, and $\eta_C$ a period of $F$.
\end{corollary}

\begin{proof}
For $y=p/D$, its $d$ distinct values are repeated
$m/d$ times in $F$. By Parseval, only the $d-1$ nontrivial characters
factoring through $\mathbb Q(D)$ can contribute to the variance.
Equations \eqref{eq:complexperiod} and \eqref{eq:joint} give
\begin{equation}\label{eq:Dvariance}
 \frac md\,\frac{p(d-1)}d\leq V_F(p/D)
 \leq\frac{p(d-1)}m .
\end{equation}
Thus $m=d$ and equality gives the indicated period expression.

Set $l=[\mathbb Q(\Delta):\mathbb Q]\geq2$. There are at least $l$
characters with codegrees conjugate to $\Delta$, all with the same
absolute Fourier coefficients. For a character factoring through
$\mathbb Q(\Delta)$ the coefficient over $F$ is $m/l$ times that
over $\mathbb Q(\Delta)$. Keeping just these $l$ terms in the
first bound of \eqref{eq:joint} and dividing by $l(m/l)^2$ gives
\begin{equation}\label{eq:deltaFourier}
 |\widehat{(p/\Delta)}_{\mathbb Q(\Delta)}(\chi)|^2
 \leq p l/m
 \qquad(\chi\ne1).
\end{equation}
By Parseval, $V_{\mathbb Q(\Delta)}(p/\Delta)$ is at most $(l-1)p/m$, whereas
\eqref{eq:complexperiod} gives at least $(l-1)p/l$. Hence $l=m$
and equality holds for each nontrivial character in
\eqref{eq:deltaFourier}. This proves the period assertion for $p/\Delta$.

The $m$ conjugates of $\Delta$ exhaust the first bound in
\eqref{eq:joint} for every nontrivial character. No conjugate occurs
twice. Thus $e_1=m$, and on the second orbit all nontrivial Fourier
coefficients of $p/f_E$ vanish. These numbers are rational positive
units by Lemma~\ref{lem:tame}, so equal one.
\end{proof}

\section{Excluding proper subfields}\label{sec:proper}

\begin{proof}[Proof of Theorem~\ref{thm:boundary}]
Use Proposition~\ref{prop:two} and Corollary~\ref{cor:simultaneous}.
Write $e=[K_2:\mathbb Q]$, $h=(p-1)/d$ and
$\beta=p/\Delta=c+\epsilon\eta_{C_0}$. Since $F$ is real, $h$ is even.
Taking the trace at the unit in \eqref{eq:trace-decomp} gives
\begin{equation}\label{eq:e}
 e=p-\operatorname{Tr}_{F/\mathbb Q}(\beta)
   =d(h-c)+1+\epsilon .
\end{equation}
In particular $c\leq h$ and $e\ne1$, since $e>0$ and $d\geq2$.

\emph{The bound from the second field.}
Choose a simple $X$ whose image $y$ in $K_2$ is irrational, possible
since the simple classes span the rational algebra. Its first
coordinate is $x=\operatorname{FPdim}(X)$. Involution acts on each
field by complex conjugation since the fusion algebra is a
$*$-algebra in its regular representation. From $\tau([X][X^*])=1$,
\begin{equation}\label{eq:secondbound}
 p=\operatorname{Tr}_{F/\mathbb Q}(\beta x^2)
      +\operatorname{Tr}_{K_2/\mathbb Q}(y\bar y)
 \ \geq\ d+1+\frac{p-1}{e}(e-1).
\end{equation}
The first term is at least $d$ by total positivity and integrality,
and the second estimate follows from \eqref{eq:complexperiod}.
Thus
\begin{equation}\label{eq:eh}
 de\leq p-1,\qquad e\leq h .
\end{equation}

\emph{When $c=h$.}
By \eqref{eq:e} we must have $\epsilon=1$ and $e=2$.
Writing $h=2k$, each conjugate of $\beta$ is a sum of $k$ terms
$(1+\zeta_p^t)(1+\zeta_p^{-t})$ over pairs in its coset.
The product of all terms over all cosets is $\Phi_p(-1)=1$.
As in \eqref{eq:agm}, the arithmetic--geometric mean inequality
gives $1=N(\beta)\geq k^d$. Thus $h=2$.

\emph{When $c<h$.}
Equations \eqref{eq:e} and \eqref{eq:eh} give $h\geq d+1+\epsilon$
and $dc\geq(d-1)h+1+\epsilon$. The periods have mean $-1/d$,
and the sum of their squared deviations is $p(d-1)/d$ by
\eqref{eq:complexperiod}. Each deviation from the mean has
absolute value at most $(d-1)\sqrt p/d$, by
Cauchy--Schwarz on the other $d-1$ deviations. Hence
\begin{equation}\label{eq:minimum}
 \min_\sigma \sigma(\beta)
 \ \geq\ \frac{(d-1)(h-\sqrt p)+1}{d}.
\end{equation}
The minimum is strictly less than one for a nonrational totally
positive unit. If $h\geq d+2$, then $(h-1)^2\geq dh+1=p$, a
contradiction. Hence $h\ge d+1+\epsilon$ forces $\epsilon=-1$ and
$d\le h\le d+1$. Now $d(h-c)=e\le h<2d$ gives $c=h-1$.
Every conjugate of $\beta$ reduces to $c-h=-1$ at the prime above
$p$. Consequently $1=N(\beta)\equiv(-1)^d\bmod p$, so $d$ is
even. Since $h$ is also even, $h=d$.

It remains to consider $e=h=d$, so $p=d^2+1$. In this case the
right side of \eqref{eq:secondbound} equals $p$. Equality in the
arithmetic--geometric mean inequality gives $\beta x^2=1$.
Thus $u=\beta x\in\mathcal O_F$ satisfies $u^2=\beta$ and
\[
 \operatorname{Tr}_{F/\mathbb Q}(u^2)=p-d=1+d(d-1).
\]
The element $u$ is irrational. In \eqref{eq:complexperiod} its
integral coefficients therefore have sum of squares at least one
and their pairwise squared differences sum to at least $d-1$.
Since $h=d$, equality holds in both bounds, giving $u=\pm\eta_B$
for one coset $B$. Reducing in $\mathcal O_F/2\mathcal O_F$ gives
\[
 \eta_{2B}\equiv\eta_B^2=\beta=d-1-\eta_{C_0}
              \equiv\sum_{C\ne C_0}\eta_C\pmod{2\mathcal O_F}.
\]
Indeed, $(\eta_B^2-\eta_{2B})/2$ is the sum of $\zeta_p^{a+b}$
over unordered pairs of distinct elements of $B$. This sum is
integral and fixed by $H_F$. Also $d$ is even and $\sum_C\eta_C=-1$.
The periods form an integral basis, so their reductions are an
$\mathbb F_2$-basis of the entire quotient, even if $2$ splits.
The left side has just one nonzero coefficient, forcing $d-1=1$.
For $d=h=2$ the two periods sum to $-1$, so
$1-\eta_{C_0}=2+\eta_C$ for the other coset $C$.

\emph{The two dimensions.}
We have proved $h=e=2$, whence $p=2d+1$, $r=d+2$, and
$\beta=2+\zeta_p^t+\zeta_p^{-t}$ for some $t\not\equiv0\bmod p$.
The largest conjugate of $\Delta$ is $\Delta$ itself by the
spectral-radius argument in Corollary~\ref{cor:h}. The least conjugate
of $\beta$ equals $2-2\cos(\pi/p)$, giving the asserted formula.

Finally $p/D=c'+\epsilon'\eta_C$ is also a totally positive
nonrational unit. If $p\geq7$, the largest period is
$2\cos(2\pi/p)>1$ and the least is $-2\cos(\pi/p)<-1$. Positivity
forces $c'\geq2$ and the minimum being below one forces $c'\leq2$.
The minus sign gives norm $p$ and is excluded. If $p=5$ the minus
sign can be replaced by the plus sign by changing the integer and
exchanging the two periods, which sum to $-1$. Positivity and the
minimum condition again give $c'=2$. This proves all assertions.
\end{proof}

\section{The simple basis in the boundary case}\label{sec:boundary-basis}

For an odd prime $p=2d+1\geq5$, choose the primitive $p$-th root
$\zeta=-\exp(\pi i/p)$, and put $\xi=-\zeta$,
$F=\mathbb Q(\zeta)^+$, $\epsilon=(-1)^d$ and
$E=\mathbb Q(\sqrt{\epsilon p})$. Indeed $E$ is the quadratic
subfield of $\mathbb Q(\zeta)$, as seen by squaring the quadratic
Gauss sum. In detail, the sum $\sum_{u\ne0}(\frac up)\zeta^u$
transforms by the quadratic character, has squared absolute value
$p$ by character orthogonality and has conjugate equal to $\epsilon$
times itself. For the Frobenius--Perron embedding of
Theorem~\ref{thm:boundary}, $p/\Delta=2+\zeta+\zeta^{-1}$.

\begin{proposition}\label{prop:folded}
Let $\mathcal{C}$ be a complex fusion category with
$N(D)=p^{[\mathbb Q(D):\mathbb Q]}$ and $D\ne p$ for a prime $p$.
With $d=(p-1)/2$, identify its ring with the order
\eqref{eq:gluing} in $F\times E$, using the Frobenius--Perron
character first. Put $b_j=\sum_{t=-j}^j \xi^t$ for $j\geq0$.
The simple basis consists of the $d+2$ elements given by
\begin{equation}\label{eq:foldedbasis}
 X_j=(b_j,(-1)^j)\quad (0\leq j<d),\qquad
 Y_\pm=\left(\frac{b_d}2,\frac{\epsilon\pm\sqrt{\epsilon p}}2\right).
\end{equation}
Here $X_0$ is the unit. Extending the notation by
$X_d=Y_++Y_-$ and $X_{2d-j}=X_j$ for $0\leq j<d$, we have
\begin{equation}\label{eq:foldedrule}
 \begin{aligned}
 X_1X_j&=X_{j-1}+X_j+X_{j+1} &&(1\leq j<2d),\\
 X_1Y_\pm&=X_{d-1}+Y_\mp .
 \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Modulo $2$ in $\mathbb Z[\zeta]$, the sum defining $b_d$ is the
sum of all $p$-th roots of unity. Thus $b_d/2$ is integral and lies
in $F$. The second coordinates $y_\pm$ of $Y_\pm$ are roots of
$T^2-\epsilon T+(1-\epsilon p)/4\in\mathbb Z[T]$.
Reduction above $p$ takes $b_j$ to $(-1)^j$ and both $y_\pm$ to
$\epsilon/2$, so all the pairs
in \eqref{eq:foldedbasis} satisfy the gluing condition. Their first
coordinates are positive because
\begin{equation}\label{eq:foldedsine}
 b_j=\frac{\sin((2j+1)\pi/(2p))}{\sin(\pi/(2p))}\quad(0\leq j\leq d).
\end{equation}
The rational inner product $\tau(uv^*)$ on the order is, by
\eqref{eq:trace-decomp} and Theorem~\ref{thm:boundary},
\begin{equation}\label{eq:foldedtrace}
 \langle(x,y),(x',y')\rangle
 =\frac{\operatorname{Tr}_{F/\mathbb Q}((2+\zeta+\zeta^{-1})xx')
            +\operatorname{Tr}_{E/\mathbb Q}(y\overline{y'})}{p}.
\end{equation}
Now $(1-\xi)b_j=(-1)^j(\zeta^{-j}+\zeta^{j+1})$.
The pairs of exponents for $0\leq j\leq d$ are disjoint, with a
repetition inside the last pair only. Taking half the full cyclotomic
trace gives
\begin{equation}\label{eq:foldedorth}
 \operatorname{Tr}_{F/\mathbb Q}((2+\zeta+\zeta^{-1})b_i b_j)
 =p(1+\delta_{i,d})\delta_{ij}-2(-1)^{i+j}.
\end{equation}
For $y_\pm=(\epsilon\pm\sqrt{\epsilon p})/2$, the traces in $E$
of $y_\pm$, $y_\pm\overline{y_\pm}$ and $y_+\overline{y_-}$ are
$\epsilon$, $(1+p)/2$ and $(1-p)/2$, respectively.
Consequently \eqref{eq:foldedbasis} is orthonormal. Every integral
vector of norm one is a signed simple class in the original basis,
and positivity fixes each sign. Finally the Laurent polynomial
recurrence in the first factor and direct multiplication in $E$
give \eqref{eq:foldedrule}. In particular $b_{2d-j}=b_j$ and
$(b_1-1)b_d=2b_{d-1}$. In the second coordinate
$-y_\pm=(-1)^{d-1}+y_\mp$, giving the individual rules for $Y_\pm$.
\end{proof}

\section{Tensor reconstruction}\label{sec:tensor}

For $p\geq5$ let $\mathcal{U}$ be the full even-label subcategory of
the standard $\mathcal{C}(\mathfrak{sl}_2,2p-2)$, with simple objects
$P_j=V_{2j}$ for $0\leq j\leq p-1$. Write $g=P_{p-1}$. In the
notation of \cite[\S6, Conj.~6.4]{MSY}, $B_p$ is the category of
local modules over $\mathbf1\oplus g$ in the full level $2p-2$
category. Here $4\mid 2p-2$, so the standard commutative algebra
exists and its product on $g\otimes g$ is nonzero
\cite[Thm.~6.5]{KO}. A module is local when its action is unchanged
after double braiding with the algebra. For the label $j$,
the twist is $\exp(\pi\sqrt{-1}\,j(j+2)/(4p))$. Thus $g$ has twist
one, and the monodromy of $g$ with $V_j$ is $(-1)^j$ by balancing
and \eqref{eq:su2}. Since multiplication by $g$ on a module is an
isomorphism, locality is equivalent to even support. Hence $B_p$
is the category of right modules over the central algebra
$\mathbf1\oplus g$ in $\mathcal{U}$, with the ambient half-braiding.
This is also the even modularization described in
\cite[Proposition~2.4 and its proof, p.~115]{MPS11}.

For comparison, \cite[Thms.~1.17, 1.18 and 7.1]{KO} give one
simple local module for each pair of even labels $j,2p-2-j$ with
$j<p-1$, and two over the fixed label $p-1$. Their positive
dimensions are the dimensions of the underlying objects divided
by two. Thus $B_p$ has rank $d+2$ for $d=(p-1)/2$, and
\[
 \dim(B_p)=\frac12\sum_{j=0}^{p-1}
 \frac{\sin^2((2j+1)\pi/(2p))}{\sin^2(\pi/(2p))}
 =\frac{p}{4\sin^2(\pi/(2p))}.
\]
The denominator on the right is $2+\zeta+\zeta^{-1}$ with $\zeta$
as in Section~\ref{sec:boundary-basis}. It generates the real
subfield and has norm $\Phi_p(-1)=1$.

\Needspace{6\baselineskip}
\begin{theorem}\label{thm:boundary-tensor}
Let $\mathcal{C}$ be a fusion category over $\mathbb C$ with global
dimension $D$ such that $N(D)=p^{[\mathbb Q(D):\mathbb Q]}$ and
$D\ne p$ for a prime $p$. Then $\mathcal{C}$ is tensor equivalent to
a Galois conjugate of $B_p$.
\end{theorem}

By Theorem~\ref{thm:boundary}, we can apply an automorphism of
$\mathbb C$ carrying $D$ to $\Delta$. Applying it to the structure
constants preserves the fusion rules and transports the global
dimension, which is defined by the rigidity maps. We may therefore
work with a pseudo-unitary fusion category. By
\cite[Prop.~8.23]{ENO} we give it the spherical structure with positive
simple dimensions. We continue to write $\mathcal{C}$ for this conjugate.

\subsection{The trivalent generator for \texorpdfstring{$p\geq7$}{p at least 7}}\label{sec:trivalent}

By Proposition~\ref{prop:folded}, every simple object of $\mathcal{C}$
is a direct summand of a tensor power of $X_1$. To construct a tensor
functor from $\mathcal{U}$, we must also control the morphisms between
these powers. We follow the diagram construction in the proofs of
\cite[Thms.~A.1 and A.3]{EO22}. Here the simple $P_d$ must split in
the target. We therefore identify the diagram category modulo
negligible morphisms with $\mathcal U$ and construct a dominant
tensor functor by lifting the generator $P_1$.

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:trivalent}
Let $p=2d+1\geq7$ be a prime and let $\mathcal{C}$ be a pseudo-unitary
fusion category over $\mathbb C$ with its positive spherical structure.
Suppose that its simple objects, up to isomorphism, are
$\mathbf1=X_0,X_1,\ldots,X_{d-1},Y_+,Y_-$ and that they satisfy the
fusion rules~\eqref{eq:foldedrule} of Proposition~\ref{prop:folded},
where $X_d=Y_+\oplus Y_-$ and $X_{2d-j}=X_j$ for $0\leq j<d$.
Let $\mathcal{U}$ be the full even-label subcategory of the standard
category $\mathcal{C}(\mathfrak{sl}_2,2p-2)$, with simple objects
$P_j=V_{2j}$ for $0\leq j\leq2d$. Then there is a dominant tensor
functor $F_0:\mathcal{U}\to\mathcal{C}$ such that
$F_0(P_j)\simeq X_j$ for every $0\leq j\leq2d$.
\end{lemma}

\begin{proof}
We first show that $X=X_1$ admits a symmetric self-duality.
Since $d\geq3$, the decomposition
$X^{\otimes2}\simeq\mathbf1\oplus X\oplus X_2$ in
\eqref{eq:foldedrule} has three pairwise nonisomorphic simple summands.
In particular $X\simeq X^*$. By rigidity,
\begin{equation*}\trivalenttag\label{eq:spaces}
 \bigl(\dim_{\mathbb C}\operatorname{Hom}_{\mathcal{C}}
   (\mathbf1,X^{\otimes n})\bigr)_{n=0}^4=(1,0,1,1,3).
\end{equation*}
The spherical dimension of $X$ is $1+2\cos(\pi/p)>2$. Indeed, the
positive dimensions in~\eqref{eq:foldedsine}, with half the value at
$d$ for each of $Y_+$ and $Y_-$, give a positive eigenvector for
multiplication by $X$ by~\eqref{eq:foldedrule}. The corresponding
eigenvalue is $\sin(3\pi/(2p))/\sin(\pi/(2p))$.

Let $j_Z:Z\to Z^{**}$ be the pivotal isomorphism of an object $Z$.
The pivotal transpose of $h:Z\to Z^*$ is $h^*j_Z$. This operation is
an involution. Thus, for an isomorphism $u:X\to X^*$, we have
$u^*j_X=\epsilon u$ with $\epsilon=\pm1$.
Consider $W=X^{\otimes3}$ and the induced isomorphism
$h=u^{\otimes3}:W\to W^*$, using the canonical identification of the
dual tensor product in reverse order. Monoidality of the pivotal
structure gives $h^*j_W=\epsilon^3h$.

Choose $0\ne v:\mathbf1\to W$. Since $v^*h$ is nonzero and the unit
has multiplicity one in $W$ by~\eqref{eq:spaces}, we have $v^*hv\ne0$.
Transposing this scalar and using naturality of the pivotal structure,
we get $v^*hv=v^*h^*j_Wv=\epsilon^3v^*hv$. Hence $\epsilon=1$.

\smallskip
\noindent\emph{The category of diagrams.}
Work in a pivotal strictification \cite[Thm.~2.2]{NS}. Using $u$ to
identify dual strands with the original strands, we consider the
pivotal category on the powers of $X$ whose morphisms are linear
combinations of diagrams evaluated in $\mathcal C$ using $v$, cups
and caps. We mark a corner at each vertex to record the order of
its legs until rotation invariance has been proved. Let $\mathcal V$ be its
additive idempotent completion. The realization
$F:\mathcal{V}\to\mathcal{C}$ is a faithful pivotal strong monoidal
functor. Indeed, morphisms between the summands defined by idempotents
$e,e'$ have the form $e'ae$, where $a$ is a matrix of evaluated
diagrams. If the induced morphism between the split images vanishes
in $\mathcal{C}$, then $e'ae=0$. We do not assume that $F$ is full.

For objects $A,B$ of $\mathcal{V}$, the space of negligible morphisms is
\begin{equation*}\trivalenttag\label{eq:traceideal}
\mathcal{N}(A,B)=
\{f:A\to B\mid \operatorname{tr}_A(bf)=0
       \text{ for every }b:B\to A\text{ in }\mathcal{V}\}.
\end{equation*}
Cyclicity and the partial trace identities show that $\mathcal{N}$
is a tensor ideal. The category $\mathcal{V}$ is rigid and spherical,
and its morphism spaces are finite dimensional. Each nonzero object
has positive dimension since $F$ is faithful and pivotal. Moreover,
every nilpotent endomorphism has trace zero. Indeed, its image in
$\mathcal{C}$ acts by a nilpotent matrix on each simple multiplicity
space, and the spherical trace is the sum of the ordinary matrix
traces weighted by the simple dimensions.

We can therefore apply Etingof and Ostrik
\cite[Theorem~2.6 and Remark~2.9(2)]{EO22}.
The category $\mathcal{V}/\mathcal{N}$ is semisimple, and the quotient
functor $\pi:\mathcal{V}\to\mathcal{V}/\mathcal{N}$ induces a bijection
between the isomorphism classes of indecomposable objects of
$\mathcal V$ and those of simple objects of the quotient.
In particular $\pi$ kills no nonzero object. The quotient has
simple unit since $\operatorname{End}_{\mathcal V}(\mathbf1)
=\mathbb C$ and $\operatorname{tr}(\operatorname{id}_{\mathbf1})=1$.
This also explains why the distinction between tensor and multitensor
categories in \href{https://math.mit.edu/~etingof/errorsinpapers.pdf}{Etingof's correction (\S2.17)}
does not affect the argument.

\smallskip
\noindent\emph{Identification of the quotient.}
We apply the classification of Morrison, Peters, and Snyder to the
full subcategory on the tensor powers of $\pi(X)$ in the quotient.
Its trace pairing is nondegenerate by~\eqref{eq:traceideal}.
The dimensions in degrees zero through three are those
in~\eqref{eq:spaces}. Indeed,
the cup and the cap survive since $\dim(X)>0$, and $v$ survives since
$v^*hv\ne0$. In degree four the dimension is at most three.

Normalize the bigon with both marks facing inward to one.
Bending the vertex gives nonzero maps $X\to X^{\otimes2}$ and
$X^{\otimes2}\to X$ by rigidity. Their composite is a nonzero
scalar on $X$ by multiplicity one. This scalar survives in the
quotient and scales quadratically with $v$.

Rotation acts on the line spanned by $\pi(v)$ by a cube root of
unity \cite[Thm.~5.1]{NS}. If it acted nontrivially, the twisted
trivalent diagrams with four boundary points and no internal faces
would span a space of dimension at most three. By
\cite[\S7, Prop.~7.1]{MPS17}, the loop value would then be two,
contrary to $\dim(X)>2$. Thus $\pi(v)$ is rotationally invariant,
and the category on these powers is trivalent in the sense of
\cite[Def.~2.1]{MPS17}.

For the loop value $\delta=\dim(X)$, the triangle value is then
$(\delta-2)/(\delta-1)$ by \cite[Theorem~A]{MPS17}.
The exceptional value $\delta=-1$ is excluded. We consider
$q=\exp(\pi i/(2p))$, so that $\delta=q^2+1+q^{-2}$.
By \cite[Propositions~4.2 and~4.3]{MPS17}, the category is the
nondegenerate trivalent category realized by the second Jones--Wenzl
projection in the Temperley--Lieb category at parameter $q+q^{-1}$.

At this parameter the even part of the semisimplified Temperley--Lieb
category is $\mathcal{U}$, before modularization
\cite[Proposition~2.4, proof, p.~115]{MPS11}, with $n=(p+1)/2$.
We explain why the trivalent diagrams give all morphisms between the
tensor powers of $P_1$. Group the strands in pairs. A pair decomposes
as $\mathbf1\oplus P_1$. Every planar matching is a composite of
elementary cups and caps tensored with identity strands. A cup inserted
between pairs uses the unit summand. A cup inserted inside a pair gives
a morphism from one pair to two pairs. After splitting the pairs, its
components have at most three $P_1$ factors in total. By the fusion
rules~\eqref{eq:su2} at level $2p-2$, each component is a scalar
multiple of an identity, a duality map or a trivalent vertex, or is zero.
The same argument applies to caps. Restricting the external pairs to
$P_1$ proves the assertion.

Every object of $\mathcal{V}/\mathcal{N}$ is a summand of a finite
direct sum of powers of $\pi(X)$. Since $P_1$ generates $\mathcal{U}$
under tensor products and summands, additive idempotent completion gives
a tensor equivalence
\begin{equation*}\trivalenttag\label{eq:quotient}
 E:\mathcal{V}/\mathcal{N}\longrightarrow\mathcal{U},
 \qquad E(\pi(X))\simeq P_1 .
\end{equation*}

\Needspace{6\baselineskip}\smallskip
\noindent\emph{Construction of the dominant tensor functor.}
We can apply the monoidal splitting theorem of Etingof and
Ostrik \cite[Thm.~3.10, p.~12]{EO22}. Indeed, every
nonzero indecomposable in $\mathcal V$ has positive dimension.
No vanishing of $\mathcal N$ is needed.
Composing a monoidal section of $\pi$ with a tensor quasi-inverse
of the equivalence~\eqref{eq:quotient}, we obtain a $\mathbb C$-linear
strong monoidal functor $S:\mathcal{U}\to\mathcal{V}$ with
$E\pi S\simeq\operatorname{Id}_{\mathcal{U}}$ as monoidal functors.

Both $S(P_1)$ and $X$ have simple image $P_1$ under $E\pi$.
A decomposition of either into two nonzero summands would survive
under $E\pi$, since no nonzero object is killed. Hence both are
indecomposable. The bijection on isomorphism classes in
\cite[Theorem~2.6, p.~8]{EO22} now gives $S(P_1)\simeq X$.
The functor $F_0=F\circ S$ is exact
since $\mathcal{U}$ is semisimple, and $F_0(P_1)\simeq X_1$.

Applying $F_0$ to the fusion rules~\eqref{eq:su2} at level $2p-2$ gives
\begin{equation*}\trivalenttag\label{eq:lifts}
 X_1\otimes F_0(P_j)\simeq
 F_0(P_{j-1})\oplus F_0(P_j)\oplus F_0(P_{j+1})
 \qquad(1\leq j<2d).
\end{equation*}
Put $A_j=[F_0(P_j)]$ in $K_0(\mathcal C)$. Equation~\eqref{eq:lifts}
gives
\[
 A_0=1,\qquad A_1=[X_1],\qquad
 A_{j+1}=([X_1]-1)A_j-A_{j-1}\quad(1\le j<2d).
\]
By \eqref{eq:foldedrule}, the classes $[X_j]$ satisfy the same
recurrence with the same initial values, including at the branch.
Indeed, the step $j=d-1$ gives $A_d=[Y_+]+[Y_-]$, and adding
the two rules for $Y_\pm$ gives
\[
 X_1\otimes X_d\simeq X_{d-1}^{\oplus2}\oplus X_d.
\]
Thus $A_{d+1}=[X_{d-1}]$. The same recurrence gives
$A_{d+i}=[X_{d-i}]$ for $1\le i\le d$, ending with $A_{2d}=[X_0]$. Equality of classes implies isomorphism in the
semisimple category $\mathcal C$. In particular each $Y_\pm$ is
a summand of $F_0(P_d)$, and all other simples are images of
individual $P_j$. This proves dominance.
\end{proof}

\begin{afterremark}
In fact $\mathcal N=0$. Here are two proofs.
First fix $S(P_1)\simeq X$.
The tensorators of $S$ give coherent identifications of
$S(P_1^{\otimes n})$ with $X^{\otimes n}$. The functor $S$ is faithful
because $E\pi S\simeq\operatorname{Id}$. For the cup, cap and trivalent
vertex the corresponding morphism spaces in $\mathcal U$ and
$\mathcal V$ are one-dimensional by \eqref{eq:su2}, \eqref{eq:spaces}
and the construction of $\mathcal V$. Thus the transported image of
$S$ contains all three generators, hence every evaluated diagram.
Since $\pi$ is faithful on this image, it is faithful between tensor
powers, and therefore on their finite sums and retracts. This does
not require a pivotal section.

Alternatively, the following argument after \eqref{eq:quotient}
bypasses the splitting theorem. Since $\mathcal U$ is fusion, the
bijection on indecomposables shows that $\mathcal V$ has only
finitely many indecomposable classes. Let $M$ be the sum of one
representative of each. By \cite[Lem.~2.2 and Thm.~2.6]{EO22},
$\mathcal N$ is the categorical radical, since no indecomposable has
dimension zero. In particular $\mathcal N(M,M)$ is the Jacobson
radical of the finite-dimensional algebra $\operatorname{End}(M)$.
Choose $t$ with $\mathcal N(M,M)^t=0$. Every object is a retract
of a finite sum of copies of $M$. Inserting such splittings at each
intermediate object writes a composite of $t$ negligible maps as
a matrix of sums of products of $t$ elements of $\mathcal N(M,M)$,
up to the outer inclusion and projection. Hence \emph{the same}
$t$ kills every such composite. For $f\in\mathcal N(A,B)$,
$f^{\otimes t}$ is such a composite, applying $f$ one factor at
a time and using the tensor ideal property. But a nonzero morphism
in $\mathcal C$ has a nonzero component between isomorphic simples.
Composing on the two sides gives a simple identity, whose tensor
powers are all nonzero. Thus $F(f)^{\otimes t}=0$ forces $F(f)=0$,
and faithfulness gives $f=0$. In this proof $E\pi$ is already an
equivalence, so $F_0$ can be obtained by composing $F$ with a tensor
quasi-inverse of $E\pi$.
\end{afterremark}

\subsection{The central algebra}\label{sec:central-algebra}
For $p\geq7$ let $F_0:\mathcal{U}\to\mathcal{C}$ be the functor of
Lemma~\ref{lem:trivalent}. Since $F_0(P_j)\simeq X_j$ and
$X_{2d}=X_0=\mathbf1$, we have
\begin{equation*}\trivalenttag\label{eq:unit}
 \dim_{\mathbb C}\operatorname{Hom}_{\mathcal{C}}(F_0(P_j),\mathbf1)
   =\begin{cases}
       1&\text{if }j=0\text{ or }j=2d,\\
       0&\text{otherwise}.
     \end{cases}
\end{equation*}
The right adjoint $R$ of $F_0$ is faithful and exact by
dominance and semisimplicity. By the reconstruction theorem in
\cite[Prop.~5.1 and Cor.~5.6, arXiv numbering]{BN},
$\mathcal{C}$ is tensor equivalent to the category of right modules
over the induced commutative central algebra in $\mathcal{U}$.
By adjunction and the unit multiplicities~\eqref{eq:unit},
its underlying object is $R(\mathbf1)\simeq P_0\oplus P_{2d}
\simeq\mathbf1\oplus g$.

The unit splits off in the semisimple center of $\mathcal{U}$,
leaving an invertible central object over $g$. Any two half-braidings
on $g$ differ on $P_1$ by a scalar $a$ since $g\otimes P_1$ is
simple. On $P_1^{\otimes2}$ the ratio is $a^2$ by the hexagon.
Naturality at the summand $P_1$ gives $a^2=a$, whence $a=1$.
As $P_1$ generates, the half-braiding is the ambient one. The
product $g\otimes g\to\mathbf1$ is nonzero, since otherwise $g$
would be a proper nonzero right ideal in the regular module, which
is the simple unit of the reconstructed category. All nonzero choices
are related by rescaling $g$. This identifies $\mathcal{C}$ with $B_p$.

\subsection{The exceptional small rank}\label{sec:fibpair}
We record the small-rank argument separately. The splitting below
is also a special case of the theorem on twisted Deligne products
\cite[Thm.~3.14]{ENOtw}. The four simple pairs in the lemma give an exact
factorization with commuting classes, and both universal gradings
are trivial since $U$ occurs in $U^2$ and $V$ in $V^2$.
We give a direct proof to exhibit the commutation isomorphisms.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:fibpair}
Let $\mathcal{A}$ be a pseudo-unitary fusion category over $\mathbb C$
whose complete list of pairwise distinct simple classes is
$\mathbf1,U,V,UV$, where $UV=VU$, $U^2=\mathbf1+U$ and
$V^2=\mathbf1+V$. Then $\mathcal{A}$ is tensor equivalent to
$\mathrm{Fib}\boxtimes\mathrm{Fib}$, where $\mathrm{Fib}$ denotes
the positive Fibonacci category.
\end{lemma}

\begin{proof}
Work in a strictification. Choose an isomorphism
$c:U\otimes V\to V\otimes U$ and extend it to maps
$c_{m,n}:U^{\otimes m}\otimes V^{\otimes n}\to
V^{\otimes n}\otimes U^{\otimes m}$ by crossing each $U$ past
each $V$ once. Interchange of disjoint crossings ensures both block
hexagons. For $r,s\in\{0,1\}$ choose nonzero projections
$f_r:U^2\to U^r$, $g_s:V^2\to V^s$. There are nonzero scalars
$a_r,b_s$ such that
\begin{equation}\label{eq:slides}
 \begin{aligned}
 (\operatorname{id}_V\otimes f_r)c_{2,1}
   &=a_r c_{r,1}(f_r\otimes\operatorname{id}_V),\\
 (g_s\otimes\operatorname{id}_U)c_{1,2}
   &=b_s c_{1,s}(\operatorname{id}_U\otimes g_s).
 \end{aligned}
\end{equation}
This follows by multiplicity one. Applying \eqref{eq:slides} in
the two orders to $(g_s\otimes f_r)c_{2,2}$ and comparing the
coefficients of the nonzero map $c_{r,s}(f_r\otimes g_s)$ gives
\begin{equation}\label{eq:commute}
 a_r^2 b_s^r=b_s^2 a_r^s .
\end{equation}
For $r=s=1$ we get $a_1=b_1$. Rescaling $c$ multiplies each of
these by the same scalar, so normalize both to one. The cases
$(0,1)$ and $(1,0)$ now give $a_0=b_0=1$. The crossings are
natural for the inclusions as well, by composing with both
projections of the direct sum. Repeated splittings of powers express
every morphism in either factor as a linear combination of composites
of these maps and identities. Thus the crossings extend naturally
to the two fusion subcategories. The multiplication functor from
their Deligne product uses the inverse crossing of the middle
two factors as tensorator. The block hexagons give its coherence.
It is an equivalence since the four simple pairs map bijectively
to the four distinct simples. By the rank-two classification
\cite[\S2.5]{Ost2}, the two possibilities for each factor
have global dimensions $(5\pm\sqrt5)/2$. The inherited positive
spherical structure gives $(5+\sqrt5)/2$ for each, so both are
the positive Fibonacci category.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:boundary-tensor}]
For $p\geq7$, Lemma~\ref{lem:trivalent} and the central algebra
argument in Subsection~\ref{sec:central-algebra} prove the assertion.
For $p=5$, direct multiplication in \eqref{eq:foldedbasis} gives the
hypotheses of Lemma~\ref{lem:fibpair} with $U=Y_+$, $V=Y_-$.

For $B_5$, the four simple local modules at level eight have
underlying objects $V_0\oplus V_8$, $V_2\oplus V_6$, $V_4$ and
$V_4$, respectively. Denote them by $\mathbf1,Z,U,V$.
By \cite[Thms.~7.1 and 7.2, $k=8$]{KO} their products satisfy
$U^2=\mathbf1+U$, $V^2=\mathbf1+V$ and $UV=VU=Z$.
The positive dimensions are $1,\varphi^2,\varphi,\varphi$, where
$\varphi=(1+\sqrt5)/2$. Thus Lemma~\ref{lem:fibpair} identifies both
$\mathcal C$ and $B_5$ with $\mathrm{Fib}\boxtimes\mathrm{Fib}$.
Undoing the Galois conjugation proves the assertion.
\end{proof}

Combining Theorems~\ref{thm:main} and \ref{thm:boundary-tensor}
with the rational alternative $D=p$ gives precisely the alternatives
in \cite[Conj.~6.4]{MSY}. In particular the proof of $p=2d+1$
for $D\ne p$ uses only the based ring portion of
Section~\ref{sec:category} and is independent of both tensor
classifications.

\section*{Acknowledgments}
Sebastian Burciu was supported by a grant of the Ministry of Research,
Innovation and Digitization, CNCS--UEFISCDI, project number
PN-IV-P1-PCE-2023-0264, within PNCDI~IV.
S\'ebastien Palcoux is supported by the National Natural Science
Foundation of China (NSFC) under Grant No.~12471031.

\Needspace{9\baselineskip}

\end{document}